\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[margin=1.2in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black,pdftitle={Long-time fluctuations at a Fleming-Viot lattice wall},
  pdfauthor={Mark Gladden - Astra 6.3},
  pdfsubject={Probability (math.PR), Statistical Mechanics (cond-mat.stat-mech)},
  pdfkeywords={Fleming-Viot particle system, death count, quasi-stationarity,
    pulled fronts, lattice phase, asymptotic variance}]{hyperref}

\title{Long-time fluctuations at a Fleming-Viot lattice wall}
\author{Mark Gladden - Astra 6.3\\[3pt]\small EQP.ai research laboratory}
\date{}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\calL}{\mathcal L}
\newcommand{\elln}{\ell}
\allowdisplaybreaks[2]
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{slashbig}{002F}
\fi
\begin{document}
\maketitle

\begin{abstract}
We determine the long-time variance rate of the death count per particle for a
Fleming-Viot population on the nonnegative integers with killing at
zero and uniform copying from the other particles. Every death is
counted, including copies that leave the configuration unchanged.
Time tends to infinity at fixed population before the population
grows. For the ordinary wall, the rate is of inverse cubic order in
the logarithm of population size. Its coefficient is specified by a
critical lattice wave at the fractional part of a real spectral
length. With the corresponding spectral clock, the formula also
holds throughout the bounded-above Robin window and along every
approach from below to the threshold with a diverging Robin
parameter. The proof combines a stationary conditional transform of
the count with quantitative overlap of the true configuration
kernels. It also gives stationary finite-dimensional limits and a
one-dimensional Gaussian limit for growing observation durations
in a stated range.
\end{abstract}

\section{The death count}
A random walk on the positive integers jumps right at rate \(\alpha\)
and left at rate \(\beta>\alpha\), with absorption at zero. In a
population of \(N\) such walks a death is immediately replaced by a copy
of a uniformly chosen survivor. For example, when every particle is at
site 1, every absorption leaves the population exactly where it was.
The death count nevertheless increases at rate \(N\beta\) while the
population remains there. Brunet and Derrida \cite[Section~7]{BD} ask
about this count \(Q_u\) and predict
\(\Var(Q_u/N)\) of order \(u/(\log N)^3\) on the pulled side.

Move the leftmost live site to zero. More generally let the killing
rate there be \(b>0\). The particles move to the right at rate
\(\alpha\) and, off zero, to the left at rate \(\beta\). At each
death choose a uniform other label and copy its position. Let \(Q_u\)
count all deaths through time \(u\). We study the variance per unit time of \(Q_u/N\). If \(n_j\) is the number
at \(j\), the copy rate from \(j>0\) is \(bn_0n_j/(N-1)\),
and the null copy rate is \(bn_0(n_0-1)/(N-1)\).
We use the empirical probability
\(\mu\), the wall flux \(q=b\mu(0)\), the position generator
\(\calL\), and the one-particle sub-Markov generator \(B\).
In particular,
\[
 Bf(0)=\alpha(f(1)-f(0))-bf(0).
\]
We use the notation
\[
 \begin{aligned}
 t&=\sqrt{\beta/\alpha}, & \theta&=\log t, & w&=\sqrt{\alpha\beta},\\
 b_*&=\beta-w, & \lambda_c&=\alpha+\beta-2w,\\
 L&=\log N/\theta, & A&=-\log(1-1/N).
 \end{aligned}
\]
\begin{samepage}
We consider bounded \(b=b_N>0\) in two ranges.
\begin{enumerate}
\item[(I)] \(c_N=L(b_*-b)/w\) is bounded above. Set \(n=L\).
\item[(II)] \(b\to b_*\) from below and \(c_N\to\infty\). Set
  \[
     a=\log\frac{\beta}{\beta-b},\qquad d=2(\theta-a),\qquad
     r=a+d,\qquad n=d^{-1},\qquad
     \lambda=\alpha+\beta-\alpha e^a-\beta e^{-a}.
  \]
\end{enumerate}
\end{samepage}
In either range write \(\elln=1+\log n\). The rate \(b\) is bounded
away from zero eventually. All estimates below use fixed motion rates,
a fixed upper bound on \(b\), and in (I) a fixed upper bound on \(c_N\).

The fluctuation scale comes from the positive first mode shot from a
real right zero \(R\). Write
\begin{equation}\label{eq:shots}
 \begin{gathered}
 U_s(x)=\frac{\sin(z_s(s-x))}{\sin z_s},\qquad
 k_s=\lambda_c+2w(1-\cos z_s),\\
 U_s(-1)=\bigl(1+(b_*-b)/w\bigr)U_s(0),\\
 D_s=\sum_{0\le j<s}U_s(j)^2,\qquad
 M_s=\sum_{0\le j<s}t^{-j}U_s(j).
 \end{gathered}
\end{equation}
Use the linear limit at \(z_s=0\) and hyperbolic sine for imaginary
\(z_s\). The first mode is positive on \(0\le x<s\), on the
branch described in Section~\ref{sec:shot}. Define
\begin{equation}
 t^R=N D_R/M_R,\qquad T=D_R/w,\qquad \delta=\{R\}.
 \label{eq:clock}
\end{equation}
The positive continuous periodic function \(V_\delta\) used below is
defined by a one-dimensional recurrence in Section~\ref{sec:wave}.
It depends on the motion rates through \(t\).

\begin{theorem}\label{thm:main}
For every fixed \(N\ge2\) and \(b>0\) the variance
rate \(\sigma_N^2\) in \eqref{eq:slope-def}
exists under the unique stationary law and has the same
value from every deterministic configuration. In
ranges (I) and (II) above,
\begin{equation}
                 T\sigma_N^2=V_{\{R\}}+o(1),
 \label{eq:main}
\end{equation}
with the actual length and clock in \eqref{eq:clock}.
For the ordinary wall \(b=\beta\), in particular,
\[
 \sigma_N^2=\frac{2\pi^2\sqrt{\alpha\beta}}{(\log_t N)^3}
               (V_{\{R\}}+o(1)).
\]
For stationary starts, along any sequence with phase
converging on the circle, \(k_RTv-AQ_{Tv}\)
converges on every finite grid to the Lévy process
with exponent \(K_\delta\) in \eqref{eq:coefficient}
at the limiting phase.
There is a fixed \(\epsilon>0\) in each range such that
\[
 \Var_\pi(Q_{Tv}/N)=v(V_{\{R\}}+o(1))
                  \quad(n^{-\epsilon}\le v\le n^\epsilon)
\]
uniformly in the displayed window. If \(v\) diverges
there, the count centered by its exact mean and divided
by \(N\sqrt{v V_{\{R\}}}\) converges to a standard
normal variable.
\end{theorem}

\paragraph{Proof roadmap.}
Proposition~\ref{prop:shots} fixes the clock and centering using
the real zero. The critical wave gives the phase-dependent
exponent in \eqref{eq:coefficient}. Proposition~\ref{prop:transform}
derives the conditional count transform from the product drift
\eqref{eq:driftlimit}. The feedback bound used there is
\eqref{eq:moderate-feedback} on polynomial clocks and
\eqref{eq:long-feedback} on the longer inward clocks.
Proposition~\ref{prop:window} turns the transform and a count
tail estimate into variances at the two durations in
\eqref{eq:two}. To pass to the time-first limit,
Proposition~\ref{prop:overlap} needs a bound on the remaining
covariance sum. The true endpoint overlap is established on
the long inward, Robin and moderate inward ranges in
Propositions~\ref{prop:long-overlap}, \ref{prop:robin-overlap}
and \ref{prop:moderate-overlap}, respectively.
The proof in Section~\ref{sec:conclusion} checks the ratio of
the overlap duration to the physical clock in each range.
The stationary finite-grid convergence and the Gaussian limit
for a single observation over a growing duration use the
transform and count tails.

\section{The real spectral length}\label{sec:shot}
\begin{proposition}\label{prop:shots}
There is a unique solution of \eqref{eq:clock} in the asymptotic
neighborhood specified below. In (I),
\[
 R=L+\theta^{-1}\{2\log L+\log(1+|c_N|)+O(1)\}.
\]
If \(c_N\to c\in[-\infty,\infty)\), then
\begin{equation}
 T\sim L^3 I(c)/w,\qquad
 I(c)=\int_0^1\left(\frac{\sin(Zu)}{Z}\right)^2\dd u ,
 \label{eq:Robin-clock}
\end{equation}
where \(Z\cot Z=c\) with \(0<Z<\pi\) for \(c<1\). At
\(c=-\infty\) take \(Z=\pi\), at \(c=1\) take \(Z=0\), and
for \(c>1\) take \(Z=i v\) with \(v\coth v=c\). In (II) put
\(\Delta=dR\). Then
\begin{equation}
 aR=\log N+2\log n+\log(1-e^{-r})+o(1),\qquad
 T\sim \frac{n^3e^\Delta}{w}\sim\frac{n^3 N^{d/a}}{w}.
 \label{eq:inward-clock}
\end{equation}
In particular \(R\sim L\), \(T=N^{o(1)}\), and \(\Delta\to\infty\)
in (II).
\end{proposition}

\begin{proof}
Conjugation of \(B+\lambda_c\) by multiplication by \(t^x\) gives
the symmetric rate-\(w\) second difference with the left ghost in
\eqref{eq:shots}. Its characteristic equation is
\[
 \sin z_s\cot(sz_s)=(b_*-b)/w+1-\cos z_s .
\]
For bounded \(s/L-1=o(1)\), the corresponding shot normalized at
zero is
\[
 u_s(x)=\cos(z_s x)
  -\bigl((b_*-b)/w+1-\cos z_s\bigr)\frac{\sin(z_s x)}{\sin z_s}.
\]
On writing \(Q=2L^2(1-\cos z_s)\), the function
\(u_s(Ly)/(1+|c_N|)\) and its first derivatives in \(Q,y\) differ by
\(O(L^{-1})\) on bounded sets from
\[
 \frac{\cos(\sqrt Q y)-c_N\sin(\sqrt Q y)/\sqrt Q}{1+|c_N|}.
\]
This follows from the power series, also for negative \(Q\). At the
first zero near \(y=1\) the slope is nonzero. The derivative in \(Q\)
is nonzero as well, by integrating the Wronskian of the solution and
its \(Q\)-derivative, which gives
\(u_y(1)u_Q(1)=\int_0^1 u^2\dd y\) at a zero for the limiting
normalized function. At the compactified endpoint \(c_N\to-\infty\)
the limiting initial data are those of the sine solution. Compactness
therefore gives a uniform first-root construction. On the left half
\(U_s(x)\asymp U_s(0)+x\), and on the right half
\(U_s(x)\asymp s-x\). The sine expression gives these comparisons by
the first-root bounds, with \(U_s(0)\asymp L/(1+|c_N|)\).
Geometric summation gives \(M_s\asymp U_s(0)\), and the Riemann sum
gives \(D_s/L^3\to I(c)\).

In (II) write \(z_s=i v_s\), \(v_s=d/2-\varepsilon_s\). The ghost
equation gives
\[
 \frac{1-e^{-\varepsilon_s}}{1-e^{-d+\varepsilon_s}}
   =e^{-2v_s s}.
\]
Bracketing \(\varepsilon_s\) by fixed relative perturbations of
\((1-e^{-d})e^{-ds}\) yields
\(\varepsilon_s\sim de^{-ds}\), uniformly when \(ds\to\infty\).
Indeed \(ds e^{-ds}=o(1)\), and the ratio of the two sides is
strictly increasing within the bracket. Expanding the hyperbolic sine
as a difference of exponentials and summing gives
\[
 D_s\sim n^3 e^{2v_s s},\qquad
 M_s\sim n e^{v_s s}/(1-e^{-r}).
\]
Bracketing the continuous equation \eqref{eq:clock} by these
estimates first in (I) and then in (II) gives the displayed lengths
and clock equivalents. New summands enter at zero at integer
lengths. The logarithmic derivative bounds proved next give
uniqueness in these neighborhoods. The last equivalent in
\eqref{eq:inward-clock} uses \(d\log n=o(1)\).
\end{proof}

We record the estimates on the shots that will be used in the
probabilistic argument. All constants in logarithmic displacements
are fixed. Differentiating the recurrence in \(s\) and summing the
discrete Wronskian gives, locally about \(R\),
\begin{equation}
 k_s'=-\frac{w(z_s/\sin z_s)}{D_s+O(1)},\qquad
 T(k_{R+h}-k_R)=-h+O(\elln^C/n)\quad (|h|\le C_0\elln).
 \label{eq:length-shift}
\end{equation}
In detail, the left Wronskian vanishes by the fixed ghost ratio.
The right edge crosses the zero. With \(y=s-\lfloor s\rfloor\),
the determinant there from differentiating the two sine values
in \(y\) equals \(z_s/\sin z_s\) with the sign in
\eqref{eq:length-shift}. The additional determinant from
differentiating in \(k_s\) is \(O(|k_s'|)\) by the sine power
series at bounded \(y\). This proves the derivative formula on
either side of an integer. Write \(f_s(x)=t^x U_s(x)/U_s(0)\).
In (I) the wall formula and \(|k_s'|\le Cn^{-3}\) give relative
derivative \(C/n\) on the left half. In fact the derivative in
\(k_s\) is bounded there by
\(C(x+1)^2(1+|b-b_*|x)\), and the undifferentiated normalized
shot is comparable to \(1+x/U_s(0)\). Matching at the midpoint
bounds \(|\partial_s\log U_s(0)|\le C/n\). On the right half
direct differentiation bounds the relative derivative by
\(C(n^{-1}+(s-x)^{-1})\). In (II), \(|v_s'|\le C n^{-2}e^{-ds}\)
by the ghost equation, so differentiating the hyperbolic sine
gives the same bounds. In addition, for \(s-x\ge1\),
\begin{equation}
 |\partial_s\log f_s(x)|\le C(1+ds)e^{-d(s-x)}.
 \label{eq:inward-deriv}
\end{equation}
For this inequality use
\(f_s(x)=e^{(\theta-v_s)x}(1-e^{-2v_s(s-x)})/(1-e^{-2v_s s})\).
For \(s-x\le n\) the bound follows from the previous relative
derivative estimate, and for \(s-x>n\) all denominators are
bounded below. The replacement of \(2v_s\) by \(d\) costs a
bounded factor since \(s\varepsilon_s=o(1)\).
Summing the derivatives in \(D_s,M_s\) gives relative bounds
\(C/n\) for both. On the right in the trigonometric case use
\(U_s(x)\asymp s-x\) and in the hyperbolic case use
\(\sum U_s(x)^2/(s-x)\le CD_s/n\), by splitting at distance
\(n\). These bounds prove the integrated estimate in
\eqref{eq:length-shift}. In (II) the derivative estimate
\(|k_s'|\le Cn^{-3}e^{-ds}\) holds for all \(s\ge R\).

At integer \(J=R+O(\elln)\) we extend \(f_J\) constantly from
\(J-1\). Reflection at \(I=R+O(\elln)\) uses the same shot
with \(s=I+O(1)\), chosen by \(U_s(I+1)=t^{-1}U_s(I)\).
The ratio tends to \((s-I-1)/(s-I)\) there, which brackets the
desired value. Denote the reflected test by \(g\), its rate by
\(k_g\), and extend it constantly from \(I\).
It is increasing because survival for the killed reflected walk
is increasing in the start by ordered coupling and its large-time
first-mode limit is proportional to \(g\).
These tests are bounded below by a fixed positive constant and
have bounded neighboring ratios. For the Dirichlet tests this
follows from the left and right comparisons in (I) and the
hyperbolic formula in (II), taking account of the exponential
factor \(t^x\) at the tip. With
\[
 m_s=D_s/(U_s(0)M_s),\qquad m=m_R ,
\]
the corresponding \(m_g\) uses the sums through \(I\).
The omitted terms change \(D_s\) by \(O(1)\) and \(M_s\) by
\(O(t^{-I})\). Thus \(m_s/m=1+O(\elln^C/n)\) locally, also for
reflection, and \(C^{-1}\le m\le Cn^3\).

Both killed strip operators have gap at least \(c/n^2\)
above the first eigenvalue of the negative generator.
To see this for (I), scale the angle by strip length in the ghost
equations. With a finite limiting Robin parameter, each root is
simple by the same Wronskian and the second root stays separated
from the first. A bounded scaled spectral interval contains
only the roots given by the limiting equation, since the
analytic shot and its derivatives converge there. With the
parameter tending to minus infinity the first two roots tend to
\(\pi,2\pi\) by the sine limit. Reflection at the right
changes the bounded scaled equation by \(O(1/L)\), by the
bounded end displacement or by the right ghost equation.
In (II), deleting the wall site gives a symmetric operator
bounded above by \(-\lambda_c\), also for reflection since
its right ghost ratio is \(t^{-1}<1\). Interlacing and
\(k_s\le\lambda_c-c/n^2\) give the gap. The squared coordinates
of the normalized mode are at least \(n^{-C}e^{-\Delta}\)
throughout these strips, omitting \(\Delta\) in (I), by the
bounds for \(U_s\) and \(D_s\). In (II) the same arguments at
\(I_0=\lfloor L/4\rfloor\) give a reflected test \(g_0\)
with squared wall coordinate at least \(c/n\),
\(\max g_0\le C e^{aI_0}\), and
\begin{equation}
 0\le k_0-\lambda\le Cn^{-2}e^{-d I_0}.
 \label{eq:short-reflect}
\end{equation}

Finally, \(I(c)\sim e^{2c}/(8c^3)\) as \(c\to\infty\),
by integration of the squared hyperbolic sine and
\(v=c+O(ce^{-2c})\).
In (II), \(d=2\log(1+c_N/L)\). If \(c_N^2/L\to0\),
then \(dR=2c_N+o(1)\) and \(n\sim L/(2c_N)\), so the two
clock expressions match. Outside this overlap we use
\eqref{eq:inward-clock} or the exact clock \eqref{eq:clock}.

\section{A critical lattice wave}\label{sec:wave}
Set \(C_* =\lambda_c/w\). We first construct a function \(F\) on
\((0,\infty)\). For the unrestricted walk on \(\mathbb Z\) with the
same motion rates, add binary splitting at rate \(\lambda_c\) and
freeze particles when they reach \(-m_0\). Let \(F^{(m_0)}_j\) be
one minus the Laplace transform of the total number frozen, with
parameter \(m_0 zt^{-m_0}\), for a start from \(j\ge-m_0\)
and \(z>0\). The sum of \(t^x\) over living and frozen particles
is a nonnegative local martingale. Indeed its motion drift
\(-\lambda_c t^x\) cancels the splitting drift. Its expectation
bounds the expected frozen count by \(t^{j+m_0}\), so the total
frozen count is finite almost surely. This construction is used
only to obtain a deterministic test function.

First-event conditioning, with \(U_j=F^{(m_0)}_j/(zt^j)\), gives
\[
 U_{j-1}-2U_j+U_{j+1}=C_* zt^j U_j^2,\qquad
 U_{-m_0}=m_0+o(1),\qquad 0\le U_j\le (zt^j)^{-1}.
\]
Thus \(U_j\) decreases convexly to zero. The chord to site zero
bounds \(U_j\le |j|+1/z\) to the left. The second differences
on the negative axis, multiplied by \(1+|j|\), are summable
uniformly for \(z\) in compact positive sets. Extracting along
sites and telescoping the recurrence from zero to \(-m_0\) shows
that the limiting left slope is \(-1\), since
\(U_{-m_0}/m_0\to1\). The intercept is finite by weighted
summability. The difference of two candidates solves
\(\Delta^2 V_j=c_jV_j\) with \(c_j>0\), has left slope zero,
and tends to zero on the right. If its left limit is positive,
the recurrence summed from minus infinity gives strict increase
while it is positive, a contradiction. A negative left limit
gives the opposite contradiction. For zero left limit the
discrete maximum principle gives equality. Positivity of each
candidate follows from the slope and the recurrence at any
possible zero.

By translation and uniqueness the limit of \(zt^jU_j\) is
\(F(zt^j)\), where \(F\) is the limit at site zero. It is a
Laplace deficit \(1-\E e^{-zY_*}\) of a nonnegative random
variable \(Y_*\). Indeed the chord and translation give
continuity at zero of the limiting transform, where it takes
value one. By the Laplace representation,
\(|(z\partial_z)^k F|\le C_k F\) for \(k=1,2\). Passing to
infinity in the first-event equation gives \(F(\infty)=1\),
as its positive limiting value satisfies \(F=F^2\). In
particular \(0<F(z)<1\) at every finite positive argument.
The recurrence, in the original motion rates, is
\begin{equation}
 \alpha[F(tz)-F(z)]+\beta[F(z/t)-F(z)]
       +\lambda_c F(z)(1-F(z))=0 .
 \label{eq:wave}
\end{equation}
Summing the second differences twice from minus infinity yields
\begin{equation}
 \frac{F(zt^{-j})}{zt^{-j}}=j+B_0(z)+O((1+j)^2 t^{-j}),
 \qquad B_0(tz)=B_0(z)-1 .
 \label{eq:intercept}
\end{equation}
The remainder is uniform on \(1\le z\le t\) because the remaining
curvatures are bounded by \(C(1+j)^2t^{-j}\) and the geometric
sum with an extra distance factor has the same order.
The estimate holds after one or two log derivatives of the
remainder by the Laplace derivative bounds and termwise
differentiation of that sum. In particular \(B_0\) is twice
continuously differentiable in log coordinates.

Put
\[
 H_\delta(s)=B_0(t^{-\delta}s)-\delta,\qquad
 \psi_\delta(s)=-sH_\delta(s).
\]
Thus \(H_\delta(s)=-\log_t s+O(1)\) and its log derivatives
are bounded. There is a unique positive measure \(\Pi_\delta\)
and a real constant \(l_\delta\) such that
\begin{equation}
 \psi_\delta(s)= l_\delta s+
 \int_0^\infty(e^{-sx}-1+sx\one_{x\le 1})\,\Pi_\delta(\dd x).
 \label{eq:levy}
\end{equation}
Here is a direct construction. For integer \(j\to\infty\)
the measures \(\nu_j=t^{j+\delta}\operatorname{Law}
(t^{-j-\delta}Y_*)\) satisfy
\[
 \int(e^{-sx}-1)\,\dd\nu_j+(j+\delta)s\longrightarrow \psi_\delta(s).
\]
Consequently \(\int(1-e^{-sx})^2\dd\nu_j\) tends to
\(\psi_\delta(2s)-2\psi_\delta(s)=O(s)\) with a uniform constant.
Testing with \(s=1/\varepsilon\) and \(1/M\) bounds the
limiting upper small second mass by \(C\varepsilon\) and the
limiting upper mass above \(M\) by \(C/M\). These bounds also
give local vague compactness on \((0,\infty)\).
Use a continuous truncation equal to \(x\) near zero and
vanishing past 2, and recover the linear coefficient by testing
at \(s=1\). The two bounds remove both ends with this truncation.
Twice differentiating in \(s>0\) gives uniqueness by uniqueness
of the Laplace transform of \(x^2\Pi_\delta(\dd x)\) with
exponential damping. Changing truncations gives
\eqref{eq:levy}.

The identity \(\psi_\delta(ts)=t\psi_\delta(s)+ts\)
and uniqueness give
\begin{equation}
 \Pi_\delta(t E)=t^{-1}\Pi_\delta(E),\qquad
 \Pi_\delta(E)=t^\delta \Pi_0(t^\delta E),\qquad
 \int_{(1,t]} x\,\Pi_\delta(\dd x)=1.
 \label{eq:dilation}
\end{equation}
For the last equality compare the linear terms in the identity
using the two compensation cutoffs. The measure is nonzero.
Define
\begin{align}
 K_\delta(z)&=-l_\delta z+
   \int_0^\infty\bigl((1+x)^z-1-zx\one_{x\le1}\bigr)
                 \Pi_\delta(\dd x),\\
 V_\delta&=\int_0^\infty\log^2(1+x)\,\Pi_\delta(\dd x).
 \label{eq:coefficient}
\end{align}
The integrals converge for purely imaginary \(z\) and in a
neighborhood of zero. Geometric shell summation in
\eqref{eq:dilation} bounds all log jump moments of orders at
least two uniformly in \(\delta\) and permits exponential
weights at infinity of exponent less than one. With continuous
compensation the exponents are continuous in phase by the
dilation formula and \(\psi_\delta(1)\). The sharp-cutoff drift
alone may depend discontinuously on phase. The continuous
periodic function \(V_\delta\) is positive and bounded away from
zero. The exponent \(K_\delta\) defines a Lévy process by
compensating jumps of size \(\log(1+x)\) in \(L^2\) near zero.

For example, the mean of the coefficient over phase has a
simple value. The image of \(x\Pi_0(\dd x)\) by \(u=\log x\)
is periodic of period \(\theta\) and has mass one per period.
A phase translates this measure by \(-\delta\theta\).
Integrating translates and using Tonelli gives
\begin{equation}
 \int_0^1 V_\delta\,\dd\delta
   =\frac{1}{\theta}\int_0^\infty\frac{\log^2(1+x)}{x^2}\,\dd x
   =\frac{\pi^2}{3\theta}.
 \label{eq:phase-average}
\end{equation}
For the integral, integrate by parts and substitute
\(y=1/(1+x)\) to obtain
\(2\int_0^1[-\log y]/(1-y)\,\dd y=2\sum_{j\ge1}j^{-2}\).

\section{Adjusted empirical sums and recurrence}\label{sec:recurrence}
Use the usual independent potential motion and killing clocks at
each label, with a fresh uniform parent at a killing mark. Write
\(r_e\) for event rates, retaining the null events. At a death
multiply the post-event empirical sum by \(1-1/N\) when taking
its adjusted increment \(\Delta^*\). Conditional on the victim,
the mean adjusted increment of \(N\mu(f)\) is minus the
victim's summand. This also holds on assigning a mark to a
collection of labels and passing it on at copies. It follows by
writing the new sum as the old sum minus the victim plus the
parent, whose conditional expectation is the average over the
\(N-1\) survivors. Thus \(e^{-AQ}\mu(f)\) has the linear drift
with generator \(B\), and a backward killed semigroup test
removes that drift. This identity also allows discarding marked
descendants at a site boundary, in which case the semigroup is
killed there.

For a positive test \(f\) set
\[
 p_i=\frac{f(X_i)}{N\mu(f)},\qquad P_f=\sum_i p_i^2,\qquad
 v_e=1+\Delta^*\mu(f)/\mu(f),\qquad
 D_f=\sum_e r_e(v_e-1-\log v_e).
\]
If \(f\) has uniformly bounded neighboring ratios, then
\begin{equation}
 \calL\log\mu(f)=NAq+\frac{\mu(Bf)}{\mu(f)}-D_f,\qquad
 D_f+\sum_e r_e(\log v_e)^2\le C P_f .
 \label{eq:logid}
\end{equation}
For a motion, \(|v_e-1|\le C p_i\). A copy from label \(j\)
costs at most \(C(p_j+1/N)\) because the victim is at zero
for the tests used here, all of which have \(f(0)\le C\inf f\).
Rates summed over victims per parent are bounded. Ratios \(v_e\)
stay bounded above and below, so the quadratic estimates follow
from Taylor's formula. We use this estimate for this class of
positive tests throughout. A quotient \(\eta(\phi)=
\mu(f\phi)/\mu(f)\) has linearized drift obtained by applying
\(B\) to numerator and denominator, with drift error and
bracket rate bounded by \(C P_f\) for \(|\phi|\le1\).
Its exact event increment is
\[
 \frac{\Delta^*\mu(f\phi)-\eta(\phi)\Delta^*\mu(f)}
      {\mu(f)+\Delta^*\mu(f)} .
\]
Expanding the reciprocal produces a product of two share-size
increments. The same calculation permits bounded time-dependent
tests. Time-dependent linear terms use the ordinary derivative.
Unbounded exponential tests can be localized in the maximum.
Its increase over a bounded time is bounded by the number of
motion jumps, dominated by a Poisson variable of rate
\(N(\alpha+\beta)\). Stationary log identities with bounded
increments follow by clipping the log and dominated convergence.

For each fixed \(N\) and \(b>0\), there is a unique stationary
law \(\pi\) on the site-count configurations. Moreover the
variance rate
\begin{equation}
 \sigma_N^2=\lim_{u\to\infty}u^{-1}\Var(Q_u/N)
 \label{eq:slope-def}
\end{equation}
exists and has the same value under stationarity or from any
deterministic configuration. To prove these assertions use
\(h(x)=t^x(1+(b-b_*)x/w)\) for \(b\ge b_*\), with rate
\(k=\lambda_c\), and \(h(x)=e^{ax}\) for \(0<b<b_*\), with
rate \(k=\lambda>0\). In both cases \(Bh=-kh\).
A label at the maximum is marked at time zero. Before the first
marked label reaches zero, marks only grow, with probability
\(j/(N-1)\) per death when there are \(j\) marks. The expected
number of deaths before that time is at most
\((N-1)\sum_{j=1}^{N-1}1/j\). For a fixed duration \(u\) the
probability of a marked wall hit tends to zero as the starting
maximum diverges, by the Poisson bound on all motions. The
expected further deaths during \(u\) are bounded by \(Nbu\)
times this probability. Choose \(u\) large at fixed \(N\).
Equation \eqref{eq:logid} then gives negative drift of
\(\log\mu(h)\) on this skeleton off a finite set. Bounded
log jumps and finite exponential moments of the number of
events on the skeleton give, by Taylor expansion at exponent
zero, a geometric drift for \(W=\mu(h)^\eta\) with small
\(\eta>0\). Its sublevels are finite. Return to a finite set
has finite expected time by summing the stopped drift.
Prescribed motions with no deaths give irreducibility, and
holding gives aperiodicity. This proves positive recurrence.

For clarity, geometric drift and finite sublevels give a
geometrically decaying meeting bound at fixed \(N\). Iterate
the drift so that \(\E W'\le C_0+\rho W\) with \(\rho<1\).
Take a pair weight \(P=W(x)+W(y)\) and a sublevel large enough
that \(\E P'\le\rho'P\) outside, with \(\rho'<1\).
On the sublevel there is a common atom of positive mass for the
two endpoint laws, by prescribed motions and holding. With
sufficiently small \(\epsilon>0\), the expected failure weight
\(1+\epsilon P'\) is at most \((1-c)(1+\epsilon P)\)
for some \(c>0\) both inside and outside. Truncation after
iterating the single-chain drift gives \(\pi(W)<\infty\).
Use a coupling of true skeleton endpoints, fill each interval
by its conditional marked bridge, and synchronize subsequent
events following agreement. For site counts, one may reassign
labels by site at agreement, which preserves future event laws.
With a second process started independently from equilibrium at
the end of an earlier counting interval, Hölder's inequality
and Poisson domination bound the absolute covariances of
stationary unit count increments by a summable geometric
sequence at this \(N\). Expansion of the variance of a sum of
increments gives \eqref{eq:slope-def}. A final fractional
interval has bounded second moment and changes the variance
divided by duration by \(o(1)\) by Cauchy--Schwarz. In a coupling
from a deterministic state to equilibrium, the count difference
has bounded \(L^2\) uniformly in time at this \(N\), by summing
per-skeleton fourth norms times fourth roots of the failure
probabilities. The reverse triangle inequality for centered
variables gives equality of the two rates.

\section{Bounds on the cloud}\label{sec:cloud}
Two consequences of the adjusted identities will be useful. The
bounds in this section and the following sections hold along any
sequence in the indicated ranges. We use \(O(\elln^C)\) for bounds
by a fixed power of \(\elln\), with a fixed multiplicative
constant. The constants can change between occurrences.

\subsection{Upper flux and count estimates}
For reflection at \(I\) let \(S_v,P_v\) be the killed
semigroup applied respectively to \(1,b\one_0\), extended
constantly from \(I\). Then \(P_v=-S'_v\).
The ratio \(P_v(x)/S_v(x)\) is decreasing in \(x\) because the
two-by-two ordered minors of the killed kernel are nonnegative
by interchanging the two paths at their first meeting, which
cancels all crossing pairs. The ratio at \(I\) increases in
\(v\), since the semigroup ratio at a later time is an average
of earlier ratios. Use the quotient \(\mu(P_v)/\mu(S_v)\)
as a backward test, with \(v\) the remaining duration. The
first-order drift at sites strictly above \(I\) is
nonpositive because the extra term in its numerator is
\(-P'_v(I)+[\mu(P_v)/\mu(S_v)]S'_v(I)\le0\). Elsewhere the
first-order terms cancel. If \(s_*\) is the squared normalized
mode at zero, then
\[
   s_*e^{-k_g v}\le S_v(0)=\min S_v\le\max S_v
      \le e^{-k_g v}\max g .
\]
The lower bound is the diagonal term in the symmetric spectral
expansion, and the upper follows by applying the semigroup to
\(g\ge1\). The ordering is by coupling. Neighboring survival
ratios are bounded by the equation and \(S'_v\le0\).
The quotient calculation with \(P_v/S_v\le b\) bounds its
jumps, drift error, and bracket rate by \(C\max g/(Ns_*)\).

We use the following elementary concentration estimate. For a
compensated jump martingale of jump bound \(h\) and bracket
bound \(v\), the probability of an absolute crossing of \(x\)
by the terminal time is at most
\(2\exp[-x^2/(2(v+hx))]\). Indeed the exponential compensator
for log parameter \(0<z<1/h\) is bounded by
\(z^2 v/[2(1-zh)]\) by the exponential series. Stop at the
crossing, take \(z=x/(v+hx)\), and use both signs.

In (I) choose \(I=\lfloor R-C_1\log n\rfloor\). For any
specified fixed inverse power, the bound \(C\max g/(Ns_*)\)
is smaller than that power for large enough fixed \(C_1\).
The spectral gap and the minimum mode coordinate show that
after a backward duration \(U=C_2n^2\log n\), the quotient of
the two survival tests is within any prescribed inverse power
of \(k_g\), uniformly in the starting state. Here and below
the first-mode ratio is the killing rate by summing the left
eigenvector equation. Apply the martingale estimate at each
deterministic endpoint. A polynomially fine mesh of the next
\(n^2\) units extends the estimate across the entire block:
the change of \(q\) is at most \(b/N\) per event, and
Poisson domination makes a crossing of the allowed slack
between mesh points exponentially unlikely. The count
compensator satisfies the same concentration on that block
since \(AQ\) has drift \(NAq\), jumps \(A\), and bracket
rate \(O(1/N)\). In particular, from any start before the wait
\(U\), except with probability \(e^{-n^{10}}\), on the next
\(n^2\) units
\begin{equation}
 q\le k_g+n^{-10},\qquad
 \sup_{0\le v\le n^2}\left|A(Q_{U+v}-Q_U)
       -\int_U^{U+v}q(s)\,\dd s\right|\le1/4 .
 \label{eq:delayed}
\end{equation}
Both the power 10 in the flux tolerance and that in the
exception can be increased by adjusting the fixed constants.
The same argument works in (II) with \(\Delta\le K\log n\)
for any fixed \(K\). Use \(s_*\ge c/n\) for the reflected
mode at \(I\) by the hyperbolic sums and
\(\max g/N\le C n^2 e^{-a C_1\log n}\). The minimum mode
coordinate is still inverse polynomial, with its exponent
allowed to depend on \(K\).

In (II) use the much shorter reflection at \(I_0\) for a
different purpose. On a specified endpoint \(u=N^{o(1)}\),
outside probability \(e^{-N^{1/3}}\), simultaneously for
\(0\le s\le u\),
\begin{equation}
 \exp\{A(Q_u-Q_s)\}\le Cn^C e^{k_0(u-s)}.
 \label{eq:short-clock}
\end{equation}
Apply \eqref{eq:logid} to the backward survival test ending
with \(1\) at \(u\). Above the reflection site the omitted
backward derivative is nonnegative. From \eqref{eq:short-reflect}
the share bound for the loss and bracket is \(CnN^{-3/4}\).
The jump bound for the adjusted logarithm is the same order.
Thus \(A(Q_u-Q_s)\) is bounded by
\(-\log\mu_s(S_{u-s})+1\) with the claimed exception for
each integer \(s\), by the exponential inequality. Round
\(s\) down, using count monotonicity, and sum the exceptions.
The same bound with \(\int_s^u q\) holds by count
compensation. All constants are for a specified deterministic
subpower horizon, uniformly in the starting state.

\subsection{Spatial moment bounds}
Write \(S=\mu(t^x)\). We will prove
\begin{equation}
 \begin{array}{ll}
 \E_\pi S^{1/2}\le n^C, &\text{in (I)},\\
 \E_\pi S\le n^C,\quad
 \E_\pi\mu([j,\infty))\le C n^C e^{-r_0 j},
     &\text{in (II)},
 \end{array}
 \label{eq:spatial}
\end{equation}
where \(r_0\) is the larger root of
\(\alpha+\beta-\alpha e^s-\beta e^{-s}=k_0\), so that
\(r_0\ge r-Cd e^{-dI_0}\). For any specified deterministic
upper height \(j_{\max}=N^{o(1)}\) the tail bound holds
uniformly over integers \(1\le j\le j_{\max}\).

First consider (I) and put \(D=n^2\) for the block duration.
Call a block successful when the rate and count inequalities
of \eqref{eq:delayed} hold, with the count primitive allowed
slack ensuring
\(A(Q_v-Q_s)-k_g(v-s)\le 2\) on every subinterval. Use the
first crossing of the inequalities as a stop. For particles
initially positive and their descendants until return to zero,
the adjusted identity gives
\(\E[e^{\lambda_c D-AQ_D}S_D^{\rm old}]\le S_0\).
The rest is composed of excursions entering from zero, with
immigration rate at most \(\alpha N\). Apply the same identity
to each entry, using the upper increment bound on success and
then dropping the success event before taking the expectation
given the entry. Because \((k_g-\lambda_c)D=O(1)\), the new
mass has expected contribution on success at most \(C(1+D)\).
The expectation of the old mass on success is at most \(CS_0\),
and on success with \(k_gD-AQ_D>D_0\) it is at most
\(Ce^{-D_0}S_0\).

We show that, for every fixed \(D_0\) and \(\epsilon>0\),
\begin{equation}
 \Prob_x(\text{success},\ k_gD-AQ_D\le D_0)\le\epsilon
     \quad\text{if } S_0>n^{C_3},
 \label{eq:seed}
\end{equation}
for a sufficiently large fixed \(C_3\).
On the event in question both complementary intervals
bound the count error, so \(A(Q_v-Q_s)-k_g(v-s)\) stays
within \(D_1=D_0+10\) on all subintervals.
If the maximum is above \(L+C_0\log n\), start a mark
there and choose a fixed initial time \(b_0\) large enough
to obtain \(K_0\) marks up to exception \(\epsilon/3\)
on this event. Indeed the count is at least
\(\lfloor N(k_g b_0-D_1)/2\rfloor\) by that time, and
before any marked wall hit the first that many fresh parent
choices give a binomial lower bound with probability parameter
\(1/(N-1)\). The binomial tail is taken before restricting to
the event. For fixed \(b_0\), the marked paths stay within a
fixed distance of the maximum except with probability
\(\epsilon/3\), by domination by a bounded-rate branching
walk (the rate per parent is bounded). In particular no
marked path reaches zero during the wait on this event.

Give each chosen mark a separate slab, using a coordinate
\(i\) increasing to the left with the seed at 1 and killing
at 0 and \(H\), for \(H=\lceil L+C_4\log n\rceil\) with
\(\theta C_4>5\) and \(C_0>C_4+1\).
The slabs lie in the positive ray and the marked sets of
labels are disjoint, even if the slabs intersect. Let
\(p_v(i,j)\) be the symmetric rate-\(w\) walk kernel killed
at those ends. The backward test targeting \(H-1\) is
\[
 h_v(i)=e^{(k_g-\lambda_c)v}t^{H-1-i}p_v(i,H-1).
\]
Multiply the sum over marked particles by
\(e^{k_g s-A(Q_{b_0+s}-Q_{b_0})}\), where \(s+v=D-b_0\),
and stop the exponent on leaving \([-D_1,D_1]\).
This is a martingale, with each initial value at least
\(ct^H/H^3\). Here are the kernel bounds used in the
second-moment estimate.
For time comparable to \(H^2\), the killed sine expansion
has modes
\(2\sin(\pi k i/H)\sin(\pi k j/H)/H\) and exponential
factors \(e^{-2wv(1-\cos(\pi k/H))}\). After division by
the endpoint sines and multiplication by \(H\), convergence
to the corresponding continuum series is uniform on the
closed unit square by the bound
\(|\sin(kx)|\le k\sin x\) for \(0\le x\le\pi\).
The resulting kernel is bounded below by a positive
constant. For positivity, split the time in thirds. From a
boundary, the limiting kernel divided by the boundary sine
is nonnegative by convergence and has nonzero first sine
coefficient. It is positive on an interior open interval.
The middle interior heat kernel is strictly positive by the
heat maximum principle. The argument applies from each
boundary or interior start and compactness yields a uniform
lower bound. In particular \(p_{D-b_0}(1,H-1)\ge c/H^3\).
For all \(v\ge0\) and \(i\le H/2\),
\(p_v(i,H-1)\le C i/H^3\). Hit the midpoint first,
with probability \(O(i/H)\), then use the half-line
reflection formula. The difference of free kernels at
distances \(m-1,m+1\), \(m\asymp H\), is
\(O(H^{-2})\) by integrating the Fourier integral
of \(\sin z\,e^{-2wv(1-\cos z)}\) twice by parts.
The second derivative has bounded integral uniformly in
\(v\), by \(1-\cos z\ge c z^2\) on \([-\pi,\pi]\).
For the other half use \(p_v\le1\).

Apply the nonnegative adjusted identity and then drop the
stopping indicator. The expected integrated occupation at
\(i\) per seed before the stop is bounded by
\[
 C_{D_1}t^{i-1}\int_0^\infty p_s(1,i)\dd s.
\]
The Green integral equals
\((H-i)/(wH)\) by the second difference equation.
The bracket rate of the stopped martingale is bounded by
\(C_{D_1}\) times the sum of squared current and neighboring
tests. Indeed each parent rate is bounded and common rescaling
costs \(C(\sum h_v)^2/N\le C\sum h_v^2\). This bound
includes the exit jump. Summing against occupation, using
\(\sum i^2t^{-i}<\infty\) and the exponential saving for
\(i>H/2\), gives variance at most
\(C_{D_1} K_0(t^H/H^3)^2\).
The terminal martingale on the event is at most
\(e^{D_1}N=o(t^H/H^3)\). Chebyshev bounds this event by
\(C_{D_1}/K_0\). Choose \(K_0\) before the wait \(b_0\).
The estimate bounds the bracket of the sum over all marked families.

If the maximum is below \(L+C_0\log n\), use one physical
slab \((0,H')\), \(H'=\lceil L+(C_0+2)\log n\rceil\),
with every initially positive label marked, no wait, and
terminal site 1. The same sine bounds give initial
martingale at least \(cN(S_0-1)n^{-3}\).
The test is bounded by \(Ct^x\). The square is bounded by
\(Ct^{H'}t^x\), so the adjusted first moment gives a
stopped variance at most \(C_{D_1}D t^{H'}N S_0\).
Since \(t^{H'}/N\) is polynomial in \(n\), Chebyshev
gives \eqref{eq:seed} whenever \(S_0>n^{C_3}\), also
in this case.

Cauchy--Schwarz on \eqref{eq:seed} and Jensen on the
large-deficit event now give
\(\E_x[\one_{\rm success}\sqrt{S_D}]\le
\rho \sqrt{S_0}+n^C\) with \(\rho<1/2\), choosing \(D_0\)
first and \(\epsilon\) small next. For the complementary
event condition before the wait \(U\). The generator
bound \(\E_x S_s\le e^{Cs}S_0\) follows by summing the
motion contributions and using bounded rate per parent.
The conditional failure probability and Cauchy--Schwarz
therefore give, for \(s\ge U\),
\begin{equation}
 \E\sqrt{S_{s+D}}\le \rho\E\sqrt{S_s}+n^C
                           +e^{-n^8}\E\sqrt{S_{s-U}} .
 \label{eq:delayed-drift}
\end{equation}
The initial interval has finite uniform moments from each
fixed start by the generator bound. Induction on successive
intervals of length \(D\) gives a finite uniform bound
for each fixed \(N\). Taking a limsup then gives a
polynomial bound independent of the start. Bounded
truncation and convergence to stationarity prove (I) of
\eqref{eq:spatial}.

In (II), let \(P_s^+\) be the motion semigroup on the
positive ray killed at zero. For a nonnegative test \(f\)
there, and with \(E\) the event in \eqref{eq:short-clock},
the excursion decomposition gives
\begin{equation}
 \E[\one_E\mu_u(f)]\le C n^C
 \left[e^{k_0u}\mu_0(P^+_u f)+
       \alpha\int_0^u e^{k_0 v}P_v^+f(1)\dd v\right].
 \label{eq:excursion}
\end{equation}
At each entry multiply by the adjusted death discount from
entry to the terminal time, use the bound on the inverse
discount on \(E\), and drop \(E\) before conditioning on
entry. The initial positive labels obey the same inequality.
For \(f=e^{s x}\), \(s=\theta\) or
\(s_+=\theta+d/4\), the killed semigroup contributes
at most \(e^{-\lambda(s)v}e^{s x}\), where
\(\lambda(s)=\alpha+\beta-\alpha e^s-\beta e^{-s}\).
Here \(\lambda(s)-k_0\ge c/n^2\), by
\eqref{eq:short-reflect}. On failure use
\(\E_x\mu_u(f)^2\le e^{Cu}\mu_0(f)^2\), by bounded
relative motion jumps and bounded parent rates. For a
specified subpower duration we obtain
\begin{equation}
 \E_x\mu_u(e^{s x})\le C n^C+
    \bigl(C n^C e^{-cu/n^2}+e^{-N^{1/4}}\bigr)\mu_0(e^{s x}).
 \label{eq:inward-drift}
\end{equation}
Choose \(u=C'n^2\log n\), iterate and truncate to obtain
the stationary moment. For the indicator of \([j,\infty)\),
take \(u=C'(nj+n^2\log n)\) in \eqref{eq:excursion}.
Bound the initial term by the \(t^x\) moment times
\(e^{-\theta j-c u/n^2}\), which is at most
\(n^{-10}e^{-r_0j}\) by increasing \(C'\) because
\(r_0-\theta=O(1/n)\). On the positive ray killed at
zero the row \(p_i=e^{-r_0 i}\) solves
\(p(B^++k_0)=-\alpha\delta_1\). In the interior this
is the characteristic equation. At 1 the missing
term is \(\alpha p_0=\alpha\). Thus
\[
 \alpha\int_0^u \delta_1 e^{v(B^++k_0)}\,\dd v
     =p-p e^{u(B^++k_0)}\le p
\]
coordinatewise by positivity of the killed semigroup.
Sum over \(i\ge j\). The clock failure contributes at
most \(e^{-N^{1/3}}\) to the bounded indicator, uniformly
through the specified subpower heights. The root bound follows
from \eqref{eq:short-reflect} and \(\lambda'(r)\asymp -d\).
This proves \eqref{eq:spatial} with the stated range of
heights.

For subsequent use, if \(H_j=\{\max_i X_i\ge j\}\) with
\(j>0\), its stationary exit rate is at most
\(\beta\one_{H_j}\) since an exit requires a unique remaining
particle at \(j\) to step left. Stationary entry and exit
fluxes agree. Therefore
\begin{equation}
 \Prob_\pi(\text{a visit to }H_j\text{ by time }u)
    \le (1+\beta u)\pi(H_j).
 \label{eq:visit}
\end{equation}

\section{Stationary shares and the feedback estimate}\label{sec:feedback}
Take \(J=\lceil R+C_5\log n\rceil\),
\(I=\lfloor R-C_6\log n\rfloor\), with long Dirichlet test
\(f=f_J\) and short reflected test \(g\) at \(I\).
Let \(E_J=\{\max X_i<J-2\}\). For any prescribed fixed
power \(D_2\), increasing the two margins gives
\begin{equation}
 \pi(E_J^c)+\E_\pi P_g\le n^{-D_2}/T.
 \label{eq:twocaps}
\end{equation}
In (I), use \(S\ge t^{J-2}/N\) on the exception and
\(P_g\le \max g/N\). In (II), apply \eqref{eq:spatial}
with a union over labels for the exception. For \(P_g\),
use \(P_g\le C\mu(g^2)/N\) and
\(g(x)\le C e^{a(x\wedge I)}\), to get
\(C n^C e^{(2a-r_0)I}/N\). The bounds are summable
geometric estimates because \(2a-r_0\to\theta>0\).
The clock and population factors give
\begin{equation}
 \begin{aligned}
 TN e^{-r_0R}&\asymp n e^{(r-r_0)R},\\
 (T/N)e^{(2a-r_0)R}&\asymp n^5 e^{(r-r_0)R}.
 \end{aligned}
 \label{eq:cancel}
\end{equation}
Indeed \(e^{aR}/N\asymp n^2\), \(r=a+d\), and
\(T\asymp n^3e^\Delta\) by \eqref{eq:inward-clock}.
Both powers are uniform since
\((r-r_0)R=O(\Delta e^{-dI_0})=o(1)\).
For heights \(R+y\) the tail in \eqref{eq:spatial} still
uses \(e^{-r_0y}\).
These exponents are independent of the split between
the moderate and long parts of (II).

The log identity for \(f\) has relative residual
\(\mu((B+k_J)f)/\mu(f)\) of absolute value at most
\(C\one_{E_J^c}\). For \(g\) its relative residual is
\(R_g=k_g\mu(g\one_{x>I})/\mu(g)\ge0\).
Subtract their stationary log identities and use
\eqref{eq:length-shift} and \eqref{eq:twocaps} to get
\begin{equation}
 \E_\pi(D_f+R_g+P_f)\le C\elln/T .
 \label{eq:loss}
\end{equation}
For the \(P_f\) term, at every site of the strip below
\(J-1\) at least one motion changes \(f\) by a fixed
relative amount, by the eigen-equation and \(k_J\)
bounded below. At the wall use \(b-k_J\) bounded below,
which follows from \(b_* -\lambda_c=w-\alpha>0\).
The nonlinear loss controls the corresponding squared
shares. Charge the remaining sites to \(E_J^c\).

Define \(\eta=\mu(f\cdot)/\mu(f)\), projecting the sites
at and beyond \(J-1\) to that last site. The transformed
generator \({\cal D}=f^{-1}(B_J+k_J)(f\,\cdot)\) on the
strip has reversible weights \(\sigma_j=U_J(j)^2/D_J\).
The quotient calculation and \eqref{eq:loss} give
\[
 |\E_\pi\eta({\cal D}\phi)|\le C\elln T^{-1}
                       \operatorname{osc}(\phi).
\]
For \(1\le m_0\le n^{1/3}\) it follows that
\begin{equation}
 \E_\pi\eta([J-m_0,J))\le C(m_0^3+m_0^2\elln)/T .
 \label{eq:lip}
\end{equation}
To check this, solve the strip Poisson equation with the
centered indicator of the last \(m_0\) sites. The gradient
across edge \((i,i+1)\) is the cumulative centered mass
through \(i\), divided by \(w U_J(i)U_J(i+1)/D_J\).
In the last \(m_0\) sites the complementary cumulative
is bounded by \(C(J-i)^3/D_J\), hence the summed
gradients cost \(Cm_0^2\). Outside these sites the
numerator is the cumulative probability times
\(O(m_0^3/D_J)\). Summing inverse products on the
right through distances at least \(m_0\) costs
\(C/m_0\), also on the whole interval in (II) by
\(U_J(i)\ge c(J-i)\). On the remaining left half in
(I) the cumulative probability is at most
\(C(i+1)(U_J(0)+i)^2/D_J\), costing
\(Cm_0^3 n^2/D_J\). This bounds the oscillation by
\(Cm_0^2\) and proves \eqref{eq:lip}.

We also need the following normalization at stationary
deterministic times:
\begin{equation}
 \Prob_\pi\bigl(|\mu(f)/m_J-1|+P_f>n^{-\epsilon}\bigr)
       \le C n^{-\epsilon}
 \label{eq:massnorm}
\end{equation}
for a fixed \(\epsilon>0\). Use first the reflected share
\(\eta_g\) projected to \(I\), with transformed semigroup
\(K_v^g\) and generator \({\cal D}_g\). Its reversible
weights are proportional to the squared reflected shot.
Mixing uniformly to arbitrary inverse polynomial accuracy
takes \(U_*=C n^2(\log n+\Delta)\) with \(\Delta\)
omitted in (I). Indeed spectral expansion after detailed
balance bounds total variation by the inverse square
root of the minimum stationary weight times the
exponential of minus the gap times the duration.
In both ranges \(U_*/T=O(\elln/n)\).
On a backward test \(\phi=K_v^g(1/g)\) the extra
drift from projecting sites above \(I\) is
\[
 R_g\{\phi(I)-{\cal D}_g\phi(I)/k_g-\eta_g(\phi)\}.
\]
This follows by keeping the backward time derivative
\(-{\cal D}_g\phi(I)\) there while motion leaves the
projected test constant. The reflected generator on the
constant function gives
\((k_g-{\cal D}_g)K_v^g(1/g)=K_v^g(b\one_0/g)\).
The transformed birth-death chain preserves order by
skip-free coupling. Thus \(K_v^g(1/g)(I)\le1/m_g\)
and the source after multiplying by \(m_g\) lies between
zero and \((b/k_g)R_g\). The other term is damping
with coefficient \(R_g\). Stationarity and
\eqref{eq:loss} bound the integral of \(R_g\) in
expectation by \(O(\elln^2/n)\). The quotient error
and scaled martingale are negligible by \eqref{eq:twocaps},
taking \(D_2\) large and using Doob's inequality.
The backward initial value is \(1+O(n^{-10})\) by uniform
mixing. Integrating the equation, or applying Gronwall
on the event of small integrated \(R_g\), proves
\(m_g/\mu(g)=1+O(n^{-\epsilon})\) except with
probability \(O(n^{-\epsilon})\).
Off the last \(n^{1/5}\) sites the ratio \(g/f\) is
\(1+O(\elln^C n^{-1/5})\) by the length derivatives.
It is bounded on the remaining sites by the two shot
formulas and flattening. Indeed near the end it is
bounded by the ratio of the end distances on the
common strip, and the numerator is constant after
its reflecting endpoint. Use \eqref{eq:lip} to transfer
to \(f\). The claim for \(P_f\) follows from
\eqref{eq:loss}. The wait uses a stationary history before
the time of observation. We use this estimate at deterministic cuts.

\subsection{Moderate values of the inward length}
Write \(Y=R-x\), using the same projection as for \(\eta\).
Consider (I) and (II) with \(\Delta\le K\log n\), where
\(K\) is any fixed constant. In these ranges
\begin{equation}
 T\E_\pi\bigl[|q-k_R|\{\eta(Y\le n^{1/20})+n^{-1/20}\}\bigr]
     \le C n^{-\epsilon}.
 \label{eq:moderate-feedback}
\end{equation}
Indeed \eqref{eq:delayed} with a sufficiently high
polynomial precision, \eqref{eq:logid} and
\eqref{eq:loss} give \(T\E|q-k_R|\le C\elln\) by
bounding the positive part and then the signed mean.
Here \(T\le Cn^{3+K}\) in moderate (II).
A sharper bound in probability is
\( |q-k_R|\le C n^{-1/3}\) except on a set of
probability \(n^{-10}/T\). Run the adjusted backward
identities for \(1,b\one_0\) over \(u=cL\) from the past,
with \(c>0\) sufficiently small. Their brackets are
\(O(u/N)\) and jumps are \(O(1/N)\) because the
discount is at most one. The denominator in the
deterministic ratio is at least \(e^{-bu}\).
Concentration and division give a power-small error
in \(N\) relative to the deterministic ratio, with
superpolynomially small exception.

Conjugate \(B+\lambda_c\) by \(t^x\) to the symmetric
operator \(C_*^{\rm op}\). Its spectral top is at most
\(C/n^2\). This follows by dividing by the positive
eigenfunction from Section~\ref{sec:recurrence} and
expanding the quadratic form in edge differences.
The denominator of the shifted survival is at least
\(cn^{-C}\), by the reflected survival lower bound and
ordering, since \(u=O(n\log n)\).
For a fixed large \(M\), \(1+C_*^{\rm op}/M\) has
nonnegative entries and nonnegative spectrum.
Poissonizing the shifted semigroup with
\(Z\sim\operatorname{Poisson}(Mu)\) gives a derivative
factor \(Z/u-M\) in each summand.
On \(|Z-Mu|\le u^{2/3}\) bound this factor relatively
by \(u^{-1/3}\). The other terms cost at most
\(C S_{-u} e^{-c' u^{1/3}}\) in absolute value, by
the matrix norm bound \((1+C/(Mn^2))^Z\), the
\(\ell^2\) norm of \(t^{-x}\), and the Poisson tail.
The randomized expectation here represents a deterministic
matrix identity. By \eqref{eq:spatial} the starting \(S\)
is polynomial in \(n\) except on a set of probability
\(n^{-10}/T\). The shifted hazard is minus the
logarithmic derivative of this survival, giving the
probability bound. Apply \eqref{eq:lip} with
\(m_0=\lceil n^{1/20}+C_5\log n+3\rceil\). The first
term in \eqref{eq:moderate-feedback} then costs
\(C n^{-1/3}(m_0^3+m_0^2\elln)+O(n^{-10})\), and the
second costs \(O(\elln n^{-1/20})\).

\subsection{Long inward lengths}
There is an absolute choice of sufficiently large fixed
\(K\) such that in (II) for \(\Delta\ge K\log n\),
\begin{equation}
 T(1+\Delta)\E_\pi[\one_{E_J}|q-k_R|\eta(e^{-dY})]
       \le C n^{-\epsilon}.
 \label{eq:long-feedback}
\end{equation}
In this proof \(\mathcal P\) denotes a fixed polynomial
bound in \(n,1+\Delta\), with degrees independent of the
eventual choice of \(K\). The upper margin in \(J\)
is fixed first. Below that cap \(f\le C h\) with
\(h=e^{ax}\), and \(\mu(f)\ge c\). By summing
\eqref{eq:spatial} using \(a+d=r\), we have
\begin{equation}
 \E[\one_{E_J}\eta(e^{-dY})]\le \mathcal P e^{-\Delta}.
 \label{eq:weighted-share}
\end{equation}
Since \(|k_R-\lambda|\le Cn^{-2}e^{-\Delta}\), it
suffices to estimate \(|q-\lambda|\).

Take \(u=\epsilon_0 n^2\Delta\) for a small fixed
\(\epsilon_0>0\). At time \(-u\) let
\(\mathcal B=\{\eta_h(x>\rho R)>e^{-\rho\Delta/2}\}\),
where \(\eta_h=\mu(h\cdot)/\mu(h)\) and \(\rho>0\)
will be small relative to \(\epsilon_0\).
We claim
\begin{equation}
 \Prob(\mathcal B)\le\mathcal P e^{-(1-\rho)\Delta}.
 \label{eq:badshare}
\end{equation}
Split at \(\log N/a\) to get
\(\E P_h\le\mathcal P e^{-\Delta}\) by
\eqref{eq:spatial}. Below the split use
\(\mu(h^2)/N\), and above it use the maximum
probability. The transformed chain has reflected rates
\(w e^{-d/2},w e^{d/2}\) and weights
\((1-e^{-d})e^{-dx}\). Couple in order with a
stationary draw until the upper chain hits zero.
The no-hit probability from \(x\) is bounded by
\(e^{dx/2-cs/n^2}\) by applying the killed
exponential test on the positive ray. Thus an
initial site \(x\le 2R\) mixes to error
\(e^{-3\Delta}\) in time \(Cn^2(\Delta+\log n)\).
The probability of a starting maximum above \(2R\)
is at most \(\mathcal P e^{-3\Delta}\) by
\eqref{eq:spatial} (in fact it is exponentially
small in \(R\)). Run the backward transformed
indicator quotient for this duration. Its bracket
has expected integral bounded by the time times
\(C\E P_h\), and its integrated drift error squared
is bounded by the squared time times \(C\E P_h\),
since \(P_h\le1\). The deterministic initial
mixing error and the geometric tail now give
\eqref{eq:badshare} by Chebyshev.

Outside \(\mathcal B\) we next show that
\begin{equation}
 |q(0)-\lambda|\le\mathcal P e^{-c_1\Delta}
 \label{eq:typ-flux}
\end{equation}
except with additional probability
\(\mathcal P e^{-3\Delta}\) for some \(c_1>0\).
Use a test killed at \(I_0\), with terminal \(\phi=1\)
or \(b\one_0\) restricted to that strip, and write
\(v_s=e^{(B_{I_0}+\lambda)s}\phi\), extended by zero.
The supremum is \(Ct^{I_0}\) by the symmetric
contraction after conjugation by \(t^x\), since the
ground state \(h\) gives a form bound of zero for
\(B+\lambda\). For \(\mu(v_s)\) with remaining time
\(s\), the empirical drift is
\[
 (q-\lambda)\mu(v_s)+\beta\mu(I_0)v_s(I_0-1)
     +\frac{q}{N-1}(\mu(v_s)-v_s(0)).
\]
The last term is the exclusion correction. The bracket
rate is \(O(t^{2I_0}/N)\), and jumps are
\(O(t^{I_0}/N)\). The martingale primitive is bounded
by \(N^{-1/8}\) with probability at least
\(1-CuN^{-1/4}\) by Doob's inequality. The scalar
in variation of constants is
\(\exp\int_v^0(q-\lambda)\), at most \(\mathcal P\) on
every terminal subinterval by \eqref{eq:short-clock} and
\(u(k_0-\lambda)\le C\Delta e^{-dI_0}\).
Its total variation is bounded by \(Cu\mathcal P\)
by differentiation. Integrate by parts against the
martingale primitive pathwise. The scalar uses future
information, so the bound is on an ordinary integration
by parts formula.

The boundary source is exponentially suppressed. Tilt the
symmetric killed matrix once more by \(e^{\zeta x}\),
with \(\zeta=c_2 I_0/u\) and small fixed \(c_2>0\).
The increase in the top of its symmetric part is at
most \(2w(\cosh\zeta-1)\), by the row sum bound on the
change of the symmetric off-diagonals. The weighted
initial norm is bounded since \(\zeta=O(1/n)\) and the
initial conjugated test is \(O(t^{-x})\).
Integrate the derivative of the squared norm. For
sufficiently small \(\epsilon_0\), uniformly for \(s\le u\),
\[
 t^{-I_0}|v_s(I_0-1)|
  \le C e^{-\zeta(I_0-1)+2wu(\cosh\zeta-1)}
  \le C e^{-10\Delta}.
\]
Now \(t^{I_0}\mu(I_0)\le S\), so the integrated boundary
source costs \(\mathcal P e^{-5\Delta}\) up to exception
\(\mathcal P e^{-5\Delta}\) by \eqref{eq:spatial}
and Markov. The same bound applies to the missing
terminal mass at or above \(I_0\), since \(R/\Delta\to\infty\).

At the initial end divide both strip tests by
\(\mu_{-u}(h)\). From \(x\le\rho R\) the \(h\)-chain
mixes to error \(C e^{-c\epsilon_0\Delta+\rho\Delta/2}\)
by the preceding ordered coupling. The probability of
hitting \(I_0\) is at most
\(C(1+u)e^{-d(I_0-1-x)}\). Reversibility bounds the
probability at \(I_0-1\) by the ratio of stationary
weights there and at \(x\), and integration bounds
entrances. The remaining initial share costs at most
\(Ce^{-\rho\Delta/2}\) outside \(\mathcal B\), since
the transformed terminal tests are bounded. Their
geometric averages are \((1-e^{-d})/(1-e^{-r})\)
and \(b(1-e^{-d})\), respectively. The first is at
least \(c/n\), and their ratio is \(b(1-e^{-r})=\lambda\).
Choose \(\rho\) small and then \(K\) large enough
for ratio accuracy. The terminal denominator is
\(1+O(\mathcal P e^{-5\Delta})\), so the common
scalar times \(\mu_{-u}(h)\) cancels. This proves
\eqref{eq:typ-flux}.

Finally, the later share on \(\mathcal B\) needs an
additional factor. On \(E_J\),
\[
 \eta(e^{-dY})\le C e^{-\Delta/2} Z,\qquad
 Z= S/\mu(g_0).
\]
This follows from \(f\le Ch\), the identity
\(h(x)e^{dx/2}=t^x\), and \(f\ge cg_0\) below the cap
by the shot formulas. Since
\(B(t^x)=-\lambda_c t^x+(b_*-b)\one_0\) and
\(Bg_0\ge-k_0g_0\), the ratio drift and bracket satisfy
\begin{align}
 \calL Z&\le -c n^{-2}Z+C,\\
 \sum_e r_e(\Delta Z)^2
   &\le C\mu(t^{2x})/N+C N^{-1/2} Z^2 .
 \label{eq:Z}
\end{align}
For the error in the drift, the denominator relative
change is \(O(N^{-3/4})\) and the sum of rates times
absolute adjusted numerator changes is \(O(S)\).
For the bracket, square the ratio increments. The
numerator square rate is bounded by \(C\mu(t^{2x})/N\)
using the bounded parent rates. The adjusted denominator
has square rate \(O(N^{-3/4})\), which suffices for the
second term displayed.

Use a larger cap for the history only, at
\(J'=J+\lceil C_7\log(2+\Delta)\rceil\).
Kill the estimates at a visit to \(J'\) or above starting
at time \(-u-C_8 n^2R\). Let \(L'_v\) indicate survival
through \(v\). In the killed generator the increment of a
nonnegative test at a cap exit is its negative pre-jump
value. Up to exit, \eqref{eq:Z} gives the drift bound for
\(Z^2\) by the identity
\(\calL Z^2=2Z\calL Z+\sum_e r_e(\Delta Z)^2\).
Absorbing the linear term and the term \(CN^{-1/2}Z^2\)
leaves drift at most \(-cn^{-2}Z^2+Cn^2+C\mu(t^{2x})/N\).
The stationary expectation of \(\one_{\max X_i<J'}
\mu(t^{2x})/N\) is polynomial in \(n,1+\Delta\)
by geometric summation of \eqref{eq:spatial}. The resulting
bound is \(C n^C e^{(2\theta-r_0)J'}/N\).
Here \(2\theta-r_0=a+(r-r_0)\),
\(e^{aJ'}/N\) is polynomial in \(n,1+\Delta\), and
\((r-r_0)J'=O(1)\). Integrating the killed drift to time
\(-u\) from an initial square at most \(Ct^{2J'}\)
gives \(\E[L'_{-u}Z_{-u}^2]\le\mathcal P\) for large \(C_8\).
Integrating the first inequality of \eqref{eq:Z} conditionally
from \(-u\) gives
\[
 \E[L'_0 Z_0\mid\mathcal F_{-u}]
    \le L'_{-u}(e^{-c\epsilon_0\Delta}Z_{-u}+Cn^2).
\]
By \eqref{eq:visit} and \eqref{eq:spatial} the probability
of a lost history is at most
\(C(1+u+n^2R)Nn^C e^{-r_0J'}\). In
\(T(1+\Delta)\) times this bound, \eqref{eq:cancel} replaces
\(TN e^{-r_0R}\) by a fixed power of \(n\). The remaining
prefactor is polynomial in \(n,1+\Delta\), since \(R=n\Delta\).
The factors \(e^{-r_0(J-R)}\) and \(e^{-r_0(J'-J)}\)
pay for the \(n\) and \(1+\Delta\) powers respectively.
Choose \(C_5,C_7\) large enough to leave at most \(n^{-10}\).
Using \eqref{eq:badshare} and Cauchy--Schwarz at time
\(-u\), the exceptional cost on surviving histories,
before multiplication by the clock, is bounded by
\[
 \mathcal P\bigl[e^{-(1+c\epsilon_0-\rho/2)\Delta}
                 +e^{-(3/2-\rho)\Delta}\bigr].
\]
Choose \(\rho\) small enough and then \(K\) large enough
to absorb these polynomials as well as those in
\eqref{eq:typ-flux}. On the typical event use
\eqref{eq:weighted-share}. This proves
\eqref{eq:long-feedback}. The upper margin, the
choice of \(\epsilon_0,\rho\), and the polynomial degrees
here precede \(K\). The lower margin in the moderate
argument may depend on \(K\).

\section{The microscopic transform}\label{sec:transform}
\begin{proposition}\label{prop:transform}
Define \(X(v)=k_RTv-AQ_{Tv}\). In (I) and (II), for every
fixed \(C_0<\infty\) there are \(C,\epsilon>0\) such that
for \(0\le v\le1\), at a deterministic stationary left cut,
\begin{equation}
 \sup_{|\xi|\le C_0}
 \E\left|\E(e^{i\xi(X(v)-X(0))}\mid\mathcal F_0)
                     -e^{vK_\delta(i\xi)}\right|
       \le C n^{-\epsilon}.
 \label{eq:conditional-transform}
\end{equation}
Here \(X(v)-X(0)\) denotes the increment from that cut.
\(\mathcal F_0\) includes its entire past. The supremum is
outside the expectation.
\end{proposition}

The central step is to give the
test function a spectral length that depends on its Laplace
argument. The unit derivative of the spectral length in
\eqref{eq:length-shift}, after multiplying by the clock,
then produces the affine intercept in \eqref{eq:intercept}.

\subsection{The product with a moving zero}
Write \(s=e^u\) and first restrict to
\(|u|\le D_3\log n\). Fix the upper margin \(C_5\)
and the moment threshold used for \eqref{eq:sq2} in (I)
before choosing \(D_3\). Then choose the join margin
\(C_9\) after \(D_3\). Use the same factor at every particle, with
argument given by its site:
\begin{equation}
 F_u(x)=
 \begin{cases}
 \displaystyle\frac{s}{Nm} f_{R+H_\delta(s)}(x),
                 & R-x\ge C_9\log n,\\
 F(s t^{x-R}),    & R-x<C_9\log n.
 \end{cases}
 \label{eq:moving-shot}
\end{equation}
The first part is evaluated strictly before its zero.
Call the second part the tip, and the tip together with
both layers adjoining the join the edge. Let
\(F_i=F_u(X_i)\), \(U=\sum_i F_i\), \(V_2=\sum_i F_i^2\),
\(U_e=\sum_{\rm edge}F_i\) and
\(\Phi(u)=\prod_i(1-F_i)\).
Write \(\Phi_{-i}\) for the omitted product.

All factors lie between zero and one, are comparable
at neighboring sites, and satisfy
\(|\partial_u F_i|\le C F_i\).
For the tip this is the Laplace derivative bound.
For the inner shot the derivative bounds and
\(\partial_u H_\delta(e^u)=O(1)\) give the claim.
Boundedness below one in the interior follows from
the interior maximum bound below. At the join divide
both formulas by \(s t^{x-R}\).
In the tip formula \eqref{eq:intercept} gives
\[
 (\lfloor R\rfloor-x)+B_0(t^{-\delta}s)=R-x+H_\delta(s),
\]
with error smaller than any prescribed power by
increasing \(C_9\) after \(D_3\) and translating the
wave argument to \([1,t]\).
In the inner formula \(t^R=Nm U_R(0)\).
The sine series at distance \(O(\elln)\) gives the
same affine expression up to \(O(\elln^3/n^2)\)
before wall normalization. The ratio of wall values
contributes \(O(\elln^C/n)\) by the derivative bounds.
This is a relative \(O(\elln^C/n)\) discrepancy at
the join and proves the neighbor comparison there.

Write \(W=\mu(f)/m_J\), \(p_i=f(X_i)/(N\mu(f))\).
On \(E_J\) the interior terms satisfy
\(F_i\asymp sW p_i\) by the shot bounds. At the tip,
\(F_i\le C\elln^C sW p_i\) by
\(F(z)\le C z(1+|\log z|)\) for small \(z\),
\(F\le1\), and \(U_J(X_i)\ge c\) there.
Accordingly, for each fixed \(c'>0\),
\begin{equation}
 T\E\bigl[U_e e^{-c'U}+U_e\min(1,1/U)\bigr]\le C\elln^C .
 \label{eq:edgemass}
\end{equation}
If the tip share is below half, use \(U\ge csW\)
and the above comparison with the edge share. Otherwise
the two expressions are bounded and the tip share is
at least half. Use \eqref{eq:lip} for the last
\(O(\elln)\) sites and \eqref{eq:twocaps} for the
exceptional maximum. The same estimate applies with
omitted products since \(\Phi_{-i}\le e^{1-U}\).

Two square estimates have different damping
requirements:
\begin{align}
 T\E\left[e^{-c'U}\sum_{\rm int}F_i^2\right]&\le Cn^{-5},
 \label{eq:sq1}\\
 T\E[1\wedge V_2(u_-)]&\le Cn^{-5},
               \qquad u_-=-D_3\log n .
 \label{eq:sq2}
\end{align}
In (I), \(\max_{\rm int}F_i\le C n^{1+D_3-\theta C_9}\)
by the sine formula. Multiply by \(Ue^{-c'U}\)
to obtain \eqref{eq:sq1}. For \eqref{eq:sq2} discard
\(E_J^c\) and \(S>n^{C_{10}}\), choosing \(C_{10}\)
by \eqref{eq:spatial} to make the paid probability
at most \(n^{-10}/T\). Then \(W\le Cn^C S\) by
the shot formula, so \(V_2\le U^2\le
C\elln^C n^{2C+2C_{10}-2D_3}\).
In (II) the hyperbolic formula bounds the interior
terms by \(C n^{1+D_3}e^{-aY}\), from the defining
clock and \(d|H_\delta(s)|=o(1)\). Summing their
squares by \eqref{eq:spatial}, the scaled
expectation without damping costs at most
\[
 C n^{C+2+2D_3}TN e^{-r_0R}
                   n^{-(2a-r_0)C_9}.
\]
At the bottom scale and below \(J\), both pieces
are at most \(C\elln^C n^{1-D_3}e^{-aY}\):
the tip arguments are small if \(D_3\) exceeds
\(\theta C_5+1\), and \(d\log n=o(1)\).
The scaled squared sum through \(J\) costs at most
\(C\elln^C n^{C+2-2D_3}TN e^{-r_0R}
 n^{(2a-r_0)C_5}\). Apply \eqref{eq:cancel} to
choose \(D_3\) and then \(C_9\). These bounds also
hold allowing a bounded number of layers of slack.

At a wall victim \(i\) the exact copy contribution
to the drift is
\[
 b\Phi_{-i}\left[F_i-\frac{U-F_i}{N-1}\right].
\]
The victim term supplies the killing diagonal.
Replacing the omitted product in the second term by
the full product and correcting the exclusion costs
\(O(e^{-U}(U+U^2)/N)\) after summing victims.
The remaining term is \(-q\Phi U\), which still
incorporates the parent factor. Motions change one
factor. Including the scale derivative yields
\begin{align}
 (\calL+(k_R-q)\partial_u)\Phi
  ={}&-\sum_i\Phi_{-i}\{ BF_i+k_R F_i(1-F_i)\}
     \label{eq:exactprod}\\
    &+(q-k_R)\sum_i\Phi_{-i}
                \{\partial_u F_i-F_i(1-F_i)\}
     +O(N^{-1}). \notag
\end{align}
The second line tests the random flux at the actual
sensitivity of the factor. The tip costs \(CF_i\).
In the interior its absolute sensitivity is bounded by
\[
 F_i^2+C F_i\left|\partial_l\log f_l(X_i)
                       \right|_{l=R+H_\delta(s)}.
\]
The square term is covered by \eqref{eq:sq1}.
In the moderate ranges the relative derivative is
\(O(n^{-1/20})\) off \(Y\le n^{1/20}\) and bounded
inside. In long (II) it is
\(O((1+\Delta)e^{-dY})\) by
\eqref{eq:inward-deriv}. Bound each omitted product
by \(e^{1-U}\), using \(U\ge csW\) when the tip
share is below half. If the tip dominates, use
\(Ue^{-U}\le C\) and its lower bound on the
corresponding share test (\(e^{-dY}\ge c\) in the tip).
On \(E_J^c\) use the deterministic bounded sum
before introducing any factor growing with \(\Delta\).
Equations \eqref{eq:moderate-feedback} and
\eqref{eq:long-feedback} therefore make the entire
second line power-small in scaled \(L^1\).
The use of a shot normalized at the wall in
\eqref{eq:moving-shot} is essential for the inward
exponential factor.

In the first line the tip solves
\(BF_i+\lambda_c F_i(1-F_i)=0\) by \eqref{eq:wave}.
Its error is \(O(n^{-2})\) times the damped tip
sum. At the join charge the relative mismatch
\(O(\elln^C/n)\) to \eqref{eq:edgemass}.
The interior eigen-equation leaves
\((k_{R+H_\delta(s)}-k_R)F_i+k_R F_i^2\) with the
outer sign included. Using \eqref{eq:length-shift},
\eqref{eq:sq1} and \(T/N=N^{-1+o(1)}\) gives
\begin{equation}
 T(\calL+(k_R-q)\partial_u)\Phi
  =-H_\delta(s)\sum_{\rm int}\Phi_{-i}F_i
                  +O_{L^1}(n^{-\epsilon}).
 \label{eq:first-motion}
\end{equation}
On the complement of a power-small exceptional event
the last \(n^{1/5}\) share is power-small by
\eqref{eq:lip}, \(W\) is close to one by
\eqref{eq:massnorm}, and \(F_i/(sW p_i)\) differs
from one by \(O(\elln^C n^{-1/5})\) below that band.
These estimates give \(U/s=1+O(n^{-\epsilon})\)
and the same for the interior sum divided by \(s\).
For \(s\le C'\log n\), each individual factor
is power-small by \(P_f\) and the share comparisons.
Telescoping against \(e^{-U}\) costs at most
\(C V_2\), and replacing omitted factors in the
sum costs at most \(V_2\).
For larger \(s\) use \(U\ge cs\) and damping.
All undifferenced expressions in
\eqref{eq:first-motion} are bounded by \(C\elln\)
with the damped products. Thus uniformly on central
scales,
\begin{align}
 \Phi(u)&=e^{-s}+O_{L^1}(n^{-\epsilon}),\\
 T(\calL+(k_R-q)\partial_u)\Phi
      &=e^{-s}\psi_\delta(s)+O_{L^1}(n^{-\epsilon}).
 \label{eq:driftlimit}
\end{align}

\subsection{The two scale endpoints}
Continue \(\Phi\) beyond \(u_\pm=\pm D_3\log n\)
by \(e^{-vU_\pm}\), where \(v=e^{u-u_\pm}\) and
\(U_\pm=\sum_i F_{u_\pm}(X_i)\). There can be jumps
in \(u\) of size at most \(C V_{2,\pm}e^{-cU_\pm}\),
by the product telescoping bound
\(|1-z-e^{-z}|\le Cz^2\) for \(0\le z\le1\).
At the top \(U_+\ge c n^{D_3}/m\). In fact the
interior \(f_l\) is bounded below by a positive constant
on its segment, by the two halves of the shot in (I)
or the hyperbolic formula in (II), and the wave
increases beyond the join. At the bottom \(U_-\)
is power-small except on an event of power-small
probability, by the comparison for \(U/s\) above.
Furthermore \(\E\log^2(1+U_-)\le C\elln^C\).
To see this more generally, \(U_\pm\le Cn^C S\)
by \eqref{eq:moving-shot} and the shot formulas
on \(x\le R\), and by \(F\le1\le t^x/N\) on
\(x\ge R\). The factor \(e^{v_R R}\) of the
hyperbolic shot cancels in its normalization.
Now use the moment bound \eqref{eq:spatial}
on a logarithmic tail.

For the generator on a continuation, set
\(U=U_\pm\), \(V_2=V_{2,\pm}\). The exact linear
drift of \(U\) is
\(\sum_i BF_i+qU+O(U/N)\), and its bracket is
\(O(V_2)\), by bounded neighbor ratios and bounded
per-parent rates. The wall victim cost is at most
\(CU/N\) at the endpoints, since the wall value
of the factor is \(s/(Nm)\) and the minimum is
at least a fixed multiple of that value. At any
event \(U'/U\) is bounded above and below by fixed
positive constants. Taylor's formula gives
\[
 |(\calL+(k_R-q)\partial_u)e^{-vU}|
 \le C e^{-c vU}\left[
    v\bigl(\sum_i|(B+k_R)F_i|+U/N\bigr)+v^2 V_2\right].
\]
The undamped linear residual is bounded by
\(C\elln U/T+C V_2+C\elln^C U_e/n\), by the
interior, tip and join equations used above.
Integrating the displayed estimate with \(\dd v/v\)
over \((0,1)\) gives bounds in terms of
\[
 1\wedge U,\quad V_2\min(1,1/U),\quad
 U_e\min(1,1/U),\quad V_2\min(1,1/U^2),
\]
with the respective prefactors in the generator bound.
At the bottom use \eqref{eq:edgemass},
\eqref{eq:sq2}, \(V_2\le U\), and smallness of
\(\E(1\wedge U_-)\). For \((1,\infty)\) the same
bounds take an extra exponential \(e^{-c' U_+}\).
Before spending this exponential, bound the scaled
damped squares by \(C\elln^C\) using
\eqref{eq:sq1} and \eqref{eq:edgemass}. Here
\(V_2\) on the edge is bounded by \(U_e\).
Thus neither continuation costs more than
\(O(n^{-\epsilon})\) in scaled integrated
\(L^1\), including the derivative atoms at the joins.
For those atoms use the same damped square bounds
and \(|k_R-q|\le C\). The integral of the target
in \eqref{eq:driftlimit} off the central interval
is power-small since \(|\psi_\delta(s)|\le
Cs(1+|\log s|)\).

\subsection{Integration over common scale}
For nonzero purely imaginary \(z\), define
\[
 G_z=1+\frac1{\Gamma(-z)}
           \int_{\mathbb R}e^{-zu}(\Phi(u)-e^{-e^u})\,\dd u.
\]
In stationary \(L^1\) we have \(G_z=1+O_{L^1}(n^{-\epsilon})\)
uniformly on bounded frequency sets. On the central
interval this follows from \eqref{eq:driftlimit}.
On the bottom the error is at most
\(C\log(1+U_-)+Cs_-\), with \(s_-=e^{u_-}\).
Use the logarithmic moment bound and Cauchy--Schwarz
on the exceptional event, and smallness of \(U_-\)
otherwise. At the top use \(U_+\ge cn^{D_3}/m\).
At fixed \(N\) the integrals are absolutely
convergent for every state, with
\(|G_z|\le C_z(1+\log N+\elln)\) by the deterministic
bounds on \(U_\pm\). Integration by parts including
the two atoms gives
\[
 \int_{\mathbb R}e^{-zu}\,\dd_u\Phi
    =z\Gamma(-z)G_z.
\]
Indeed the derivative of \(e^{-e^u}\) integrates to
\(-\Gamma(1-z)=z\Gamma(-z)\).

For the physical-time joint generator of
\(e^{z(k_R u-AQ_u)}G_z\) the clock coefficient is
\(z(k_R-q)G_z+O_z(|G_z|/N)\), since
\(N(e^{-zA}-1)=-z+O_z(1/N)\).
There is also a simultaneous copy cross term.
Its absolute value is \(O_z(\elln/N)\), since the
sum of rates times \(|\Delta\Phi|\) at copies is
\(O(Ue^{-cU})\) in the central region and
\(O(vUe^{-cvU})\) on the continuations, by averaging
the victims and parents. The continuation bound is
integrable with a uniformly bounded integral.
These calculations count the clock jump even when
\(\Delta\Phi=0\).

Using the derivative identity to combine the clock
and product terms, \eqref{eq:driftlimit} and the
endpoint bounds identify the scaled joint drift
after dividing out the clock exponential, up to
\(O_{L^1}(n^{-\epsilon})\), as the common value in
\begin{equation}
 \frac1{\Gamma(-z)}\int_0^\infty s^{-z-1}e^{-s}
        \psi_\delta(s)\,\dd s
     = K_\delta(z).
 \label{eq:Mellin}
\end{equation}
For the equality substitute \eqref{eq:levy}, subtract
before integration and use \(\Gamma(1-z)=-z\Gamma(-z)\).
The integral of the compensated absolute integrand
costs \(O(x^2)\) below 1 and
\(O(1+\log(1+x))\) above 1, by integrating
\(s^{-1}(1-e^{-sx})\) with the \(e^{-s}\) factor.
Thus Fubini is justified. The estimates remain uniform
as \(z\) tends to zero on the imaginary axis, because
\(1/\Gamma(-z)\) is bounded there. Use the tautological
transform at zero.

To obtain the conditional estimate, fix a left-cut measurable
multiplier \(B_*\) of absolute value at most one. Write
\(g(v)=\E[B_*e^{zI_v}G_z(\mu_{Tv})]\), where \(I_v\) is the
increment of \(X\) from that cut. The joint drift and stationarity
of the positions at each deterministic time give
\[
 |g'(v)-K_\delta(z)g(v)|\le
 Cn^{-\epsilon}+|K_\delta(z)|\,\E_\pi|G_z-1|
\]
for almost every \(v\). The clock expansion and simultaneous
copy together cost \(O(T(1+\elln+\log N)/N)\), which is
power-small even in long (II). Variation of constants uses
\(\Re K_\delta(z)\le0\) and costs at most \(Cvn^{-\epsilon}\).
At both endpoints \(\E_\pi|G_z-1|\le Cn^{-\epsilon}\).
First use these bounds with the multiplier fixed, then dualize
at the chosen \(v\) and frequency. This proves
\eqref{eq:conditional-transform} with the supremum outside
the expectation.

\section{Counting tails and two durations}\label{sec:two}
\begin{proposition}\label{prop:window}
In (I) and (II), set \(F_N(v)=\Var_\pi(Q_{Tv}/N)\).
There is a fixed \(\epsilon>0\) such that uniformly for
\(n^{-\epsilon}\le v\le n^\epsilon\),
\(F_N(v)/v=V_\delta+o(1)\). In particular this holds
at \(v=m_1\) and \(v=2m_1\) for \(m_1=\lceil\elln^3\rceil\).
If \(v\to\infty\) in this window, the count centered by its
exact mean and divided by \(N\sqrt{vV_\delta}\) converges
to a standard normal variable. On each fixed finite grid,
along any sequence of converging phases, the stationary
increments of \(X\) converge jointly to the increments
of the L\'evy process with exponent \eqref{eq:coefficient}.
\end{proposition}

The transform controls weak convergence. To read a variance
from it we need a quadratic tail bound. For stationary
increments of \(X\) of scaled length at most one, there
are constants \(C,\epsilon>0\) such that
\begin{equation}
 \E[|X|^2\one_{|X|>C\elln}]\le C n^{-\epsilon}.
 \label{eq:counttail}
\end{equation}
The same argument gives exponential tails with polynomial
prefactor, apart from an event of any prescribed polynomially
small probability on the positive side in (I).

For the negative side in (I) take \(G=g\) and \(k'=k_g\),
with the lower margin chosen so that \(T\max g/N\le n^{-10}\).
In (II) put \(k'=k_{I+1}\) and take
\[
 G(x)=f_{I+1}(x)+C_{11} e^{2ax}/N\quad(x\le I),
\]
flattening at \(I\). For any fixed \(C_{12}>0\), a
large enough \(C_{11}\) gives
\begin{equation}
 (B+k')G\ge C_{12}G^2/N-C_{13}\one_0/N.
 \label{eq:correction}
\end{equation}
In the interior, the added exponential is multiplied
by \(k'-\lambda(2a)\), which tends to \(\lambda_c>0\),
and \(G\le Ce^{ax}\) with \(C\) independent of the fixed
\(C_{11}\) for large \(n\). At \(I\) the gain
\(\alpha f_{I+1}(I)\ge c e^{aI}/n\) from flattening
the Dirichlet zero dominates \(O(C_{11} e^{2aI}/N)\)
for large enough lower margin. Beyond \(I\) use
\(k'G\), and at zero the cost is \(O(C_{11}/N)\).
The bounded neighbor ratios and positive lower bound
are uniform in the fixed coefficient for large \(n\),
by comparison of the added term with
\(f_{I+1}\ge c e^{ax}/n\) throughout the strip.

Write \(Y_G(u)=k'u-AQ_u+\log(\mu_u(G)/\mu_0(G))\).
The drift of \(e^{-Y_G}\) divided by its value
equals
\[
 -\frac{\mu((B+k')G)}{\mu(G)}
       +\sum_e r_e\frac{(v_e-1)^2}{v_e}.
\]
This follows directly from the adjusted event
multipliers, including null deaths. The second
term is at most \(CP_G\) by the share calculation.
In (II), \eqref{eq:correction} absorbs it with a
residual \(O(1/N)\), using \(\inf G\ge c\).
In (I) it is deterministically \(O(n^{-10}/T)\)
and the first term is nonpositive. Localization and
nonnegativity therefore bound \(\Prob(Y_G(u)<-y)\)
by \(Ce^{-y}\) for \(u\le T\). Meanwhile
\(\log^+\mu_u(G)\) has exponential tails with
polynomial prefactor by \eqref{eq:spatial}, since
\(G\le Cn^C t^x\). Use the lower bound at time
zero and \((k'-k_R)T=O(\elln)\) to control the
negative side of \eqref{eq:counttail}.

For the positive side consider the adjusted sum
\(e^{k_J u-AQ_u}\mu_u(f_J)\), stopped on a visit
to \(J-1\) or above, including time zero. It is
a nonnegative martingale, by the adjusted identity
before that visit. With no visit, a large positive
\(X\) forces a large value of this martingale since
\(\mu_u(f_J)\ge c\) and
\((k_R-k_J)T\le C\elln\). First discard
\(\mu_0(f_J)>e^{y/4}\) by \eqref{eq:spatial},
then condition on the initial state and apply
Markov's inequality to the stopped sum. This gives
\(Cn^C e^{-cy}\) for the positive tail off the
visit event. In (I) the latter has probability
\(n^{-D_2+O(1)}\) by \eqref{eq:visit} and
\eqref{eq:twocaps}, while \(X^+\le C T\).
Choose \(D_2\) sufficiently large. In (II) for
\(0\le y\le CT\) use
\(J_y=\lceil R+C_5\log n+\epsilon_1 y\rceil\) with
small fixed \(\epsilon_1>0\). The derivative bound
for all \(s\ge R\) gives
\((k_R-k_{J_y})T\le C\elln+y/4\), and
\(c\le f_{J_y}\le C e^{ax}\) after flattening.
Equations \eqref{eq:spatial}, \eqref{eq:visit}
and \eqref{eq:cancel} now bound the visit probability by
\(Cn^C e^{-cy}\). Here the same \(r_0\) is used
through height \(R+O(\elln+T)=N^{o(1)}\).
Integration proves \eqref{eq:counttail}.

For finite-grid convergence, telescope the conditional transforms
at the deterministic cuts, subdividing intervals to length at most
one. The bounded multipliers are the exponentials of the earlier
increments. Continuity of \(K_\delta\) in phase then identifies the
joint law on the grid.

For the variance window, let \(\epsilon_t,\epsilon_b>0\) be the
powers in \eqref{eq:conditional-transform} and \eqref{eq:counttail}.
Let \(I_v\) be an increment of length \(0\le v\le1\) and let
\(Y_v\) have transform \(e^{vK_\delta(i\xi)}\).
Use \(\sin(\xi x)/\xi\) and \(2(1-\cos(\xi x))/\xi^2\),
with \(\xi=n^{-\epsilon_t/4}\), to approximate \(x\) and \(x^2\).
For \(I_v\) their expected absolute remainders below \(C\elln\)
are bounded by \(C\xi^2(1+\elln^4)\). Above \(C\elln\), the
remainders cost \(C n^{-\epsilon_b}\) by \eqref{eq:counttail},
since the trigonometric functions are bounded in absolute value
by \(|x|\) and \(x^2\) after the indicated rescalings. The same
Taylor estimates on \(Y_v\) cost \(C\xi^2\) without truncation,
by its uniform fourth moment on \([0,1]\) from
\eqref{eq:dilation}--\eqref{eq:coefficient}. The transform
error now costs at most \(C\xi^{-2}n^{-\epsilon_t}\).
Conditional Jensen's inequality for the Taylor remainders gives
the following bound for some \(\eta>0\), uniformly in \(v\).
\begin{align}
 &\E|\E(I_v\mid\mathcal F_{\rm left})-vK'_\delta(0)|\notag\\
 &\quad+
 \E\left|\E(I_v^2\mid\mathcal F_{\rm left})
       -vV_\delta-v^2K'_\delta(0)^2\right|
 \le C n^{-\eta}.
 \label{eq:conditional-moments}
\end{align}
In particular the increment variance differs from \(vV_\delta\)
by \(O(n^{-\eta})\). Stationarity and the compensator of \(Q\) give
\(m_N:=T(k_R-NA\E_\pi q)=K'_\delta(0)+O(n^{-\eta})\).

For two disjoint stationary increments of lengths at most one,
write them as centered variables \(J_1,J_2\) in chronological
order. The part of \(J_1\) bounded by \(C'\elln\) costs
\(O(\elln n^{-\eta})\) in \(\E(J_1J_2)\), using the first line
of \eqref{eq:conditional-moments} at the later left cut. The
discarded part costs \(O(n^{-\epsilon_b/2})\) by Cauchy--Schwarz
and the uniform second moment from \eqref{eq:conditional-moments}.
This bound is uniform over all lags. Partition
a duration \(v>0\) into unit blocks and at most one fractional
block. Summing the \(O((1+v)^2)\) terms and decreasing \(\eta\)
if necessary yields
\[
 \big|(NA)^2F_N(v)-vV_\delta\big|
        \le C(1+v)^2 n^{-\eta}.
\]
After division by \(v\), the error is bounded by
\(C n^{-\eta}(v+2+1/v)\).
Since \(NA=1+O(1/N)\), this proves the uniform relative
estimate for a fixed \(0<\epsilon<\eta\), at both ends of
the window. In particular, with \(m_1=\lceil\elln^3\rceil\),
\begin{equation}
 \frac{F_N(s)}{s}=V_\delta+o(1),\qquad s=m_1,2m_1 .
 \label{eq:two}
\end{equation}
If \(v\to\infty\) inside the window, telescope
\eqref{eq:conditional-transform} at \(\xi=z/\sqrt{vV_\delta}\)
for each real \(z\). The total error is at most
\(C(1+v)n^{-\epsilon_t}\), and using the exact centering
\(vm_N\) costs at most \(C|\xi|v n^{-\eta}\). Decrease the
window power so both errors vanish. The uniform third jump
moment leaves an \(O_z(v^{-1/2})\) remainder in the centered
exponent. Passing from the centered \(X(v)\) to the centered
count reverses sign and divides by \(NA\) in the stated
normalization, giving the same standard normal limit.

\section{Passing from two durations to the time-first slope}
\begin{proposition}\label{prop:overlap}
Suppose there are a nonnegative weight \(W\), constants
\(M,p>0\), and a deterministic duration \(B_N\) such that
the site-count chain satisfies
\begin{equation}\label{eq:overlap-assumptions}
 \begin{aligned}
 \E_x W(X_{B_N})&\le n^M+n^{-10} W(x)&&\text{for every }x,\\
 \sum_z\min\{p_{B_N}(x,z),p_{B_N}(y,z)\}&\ge p
       &&\text{if }W(x)+W(y)\le n^{M+2}.
 \end{aligned}
\end{equation}
Here \(p_{B_N}\) is the true endpoint kernel on site counts.
Given \eqref{eq:two}, these assumptions imply \eqref{eq:main}
if \(T\) is polynomial in \(n\) and \(B_N/T=O(\elln)\), or if
\(T\asymp n^3e^\Delta\) and
\(T/B_N\gtrsim e^\Delta/(1+\Delta\elln)\) with
\(\Delta\ge K\log n\) for a sufficiently large fixed \(K\).
\end{proposition}

\begin{proof}
Iterate the drift and
truncate to obtain \(\pi W\le2n^M\). With
\(P=W(x)+W(y)\) and \(a_0=n^{-M-1}\), the failure-weight bound for one
attempt is
\[
 1-p\one_{P\le n^{M+2}}+2/n+n^{-10}a_0P
       \le (1-c)(1+a_0P).
\]
This gives geometric failure under iteration. Fill
the attempts with true conditional marked paths and
synchronize future deaths after agreement. At the
end of the first unit block start the comparison in
equilibrium, independently of that past. The future
comparison marginal conditional on that past is
stationary because each marginal kernel is the true
one. For lag \(j\ge1\) the two versions of the later
increment coincide on meeting before its start.
Poisson domination and Hölder with powers \(4,4,2\)
give, for the stationary lag covariances of normalized
counts of length \(T\),
\begin{equation}
 |C_j|\le C(1+T)^2e^{-c(j-1)T/B_N}.
 \label{eq:covtail}
\end{equation}
In particular, fixed \(N\) summability yields
\(T\sigma_N^2=C_0+2\sum_{j\ge1} C_j\).
The finite difference \((F_N(2m_1)-F_N(m_1))/m_1\)
has full weight through lag \(m_1\), then linearly
decreasing weight to lag \(2m_1\). Expanding the
variance gives
\begin{equation}
 \left|T\sigma_N^2-\frac{F_N(2m_1)-F_N(m_1)}{m_1}\right|
             \le 2\sum_{j\ge m_1}|C_j|.
 \label{eq:timeconversion}
\end{equation}
Writing \(r_N=T/B_N\), the sum on the right is at most
\[
 C(1+T)^2\frac{e^{-c(m_1-1)r_N}}{1-e^{-cr_N}}.
\]
On polynomial clocks the exponent is at most \(-c'\elln^2\),
and the inverse denominator is \(O(\elln)\).
On long inward clocks \(\log(1+T)=O(\elln+\Delta)\),
and \((m_1-1)e^\Delta/(1+\Delta\elln)\) dominates
\(\elln+\Delta\) uniformly on the stated range.
Under either bound \eqref{eq:two} gives
\(T\sigma_N^2=V_\delta+o(1)\).
\end{proof}

A finite-grid limit can leave a nonzero contribution from
covariances at diverging lags. For example, integrate an
independent stationary two-state signal with covariance
\(r^{-1}e^{-|s|/r}\) in scaled time. Its variance after
integration tends to zero on each fixed interval as
\(r\to\infty\), and its variance rate for each fixed \(r\)
equals \(2\).

\section{True endpoint overlap for long inward lengths}\label{sec:long-overlap}
\begin{proposition}\label{prop:long-overlap}
In (II) with \(\Delta\ge K\log n\) for a sufficiently
large fixed \(K\), \eqref{eq:overlap-assumptions} holds
with \(W=\mu(e^{s_+x})\),
\(s_+=\theta+d/4\), and
\begin{equation}
 B_N=C(Rn^2\elln+n^2\Delta).
 \label{eq:longB}
\end{equation}
\end{proposition}

The all-state drift at this duration follows from
\eqref{eq:inward-drift}, with \(M\) fixed before
the small set. To obtain a uniform bound on histories
from that small set, note that for any \(s\) used
in \eqref{eq:inward-drift} the expected supremum of
\(\mu(e^{sx})\) on a unit interval is at most
\(C\mu(e^{sx})\) at its start. This follows by
summing positive increments using bounded per-parent
rates and Gronwall. Use \eqref{eq:inward-drift},
sum over integer units through \(R^5\), and apply
Markov to obtain
\begin{equation}
 \sup_{u\le R^5} W(u)\le R^{C_{14}}
 \label{eq:smallstart-history}
\end{equation}
with probability \(1-o(1)\) from any start
\(W(0)\le n^{M+2}\). Control the marginals of
any joint process in this way.

For a signed row \(z\) define
\(\|z\|_s=\sum_j e^{sj}|z_j|\) and
\(\mathcal C z=z-(z\one)\nu\), with
\(\nu_j=(1-e^{-r})e^{-rj}\). Let
\(P_u=e^{u(B+\lambda)}\), so
\(\nu P_u=\nu\) by the recurrence and \(P_u h=h\)
for \(h=e^{ax}\). Put \(s_-=\theta-d/4\).
For \(s\in\{s_-,\theta,s_+\}\) we have
\begin{align}
 \|zP_u-(zh)\nu/\nu(h)\|_s&\le C e^{-cu/n^2}\|z\|_s,\\
 \|\mathcal C(zP_u)\|_s&\le Cn e^{-cu/n^2}\|z\|_s .
 \label{eq:weighted-prop}
\end{align}
Use the \(h\)-transform and couple an initial state
and a stationary draw in order until the larger
chain reaches zero. On no agreement the tilted
test bound for the larger chain is
\(e^{(s-a)x}e^{-[\lambda(s)-\lambda]u}\) conditional
on its start at \(x\), by the killed exponential
test. The corresponding initial moment for a
stationary draw is uniformly bounded since
\(s-a\le3d/4\). Multiplying by the original \(h\)
at the start gives the first inequality by duality.
The stationary weighted norm \(\|\nu\|_s\le Cn\)
gives the second. On mass-zero rows
\(z\mathcal A=z(B+\lambda)+b z_0\nu\) has
semigroup \(z\mapsto\mathcal C(zP_u)\), by
differentiation and \(B\one=-b\one_0\).

We first establish, uniformly on \([U,R^5]\) with
\(U=C_{15}n^2\Delta\), the background estimate
\begin{equation}
 \|\mu_u-\nu\|_\theta\le e^{-\Delta/32}
 \label{eq:uniform-background}
\end{equation}
with probability \(1-o(1)\) from the same starts.
Write \(b'=Nb/(N-1)\), \(q'=b'\mu(0)\).
By applying \eqref{eq:short-clock} in its rate
version at all integer endpoints, then rounding
up using \(q'\ge0\), the forward factor
\(D(v,u)=\exp\int_v^u(q'-\lambda)\) is bounded by
\(Cn^C\) simultaneously on all subintervals of
length at most \(U\). Here the additional exponent
is at most \(C\Delta e^{-dI_0}=o(1)\).
The raw empirical drift is
\(\mu(B+\lambda)+(q'-\lambda)\mu+\mu(B_{b'}-B)\)
with the last term of norm \(O(1/N)\).
\(B_{b'}\) changes the killing rate only.
Stop at failure of \eqref{eq:smallstart-history}.
Split the compensated martingale into whole jumps
with larger site index at most \(I_0\), and the
rest. Low jumps have weighted norm \(O(N^{-3/4})\)
and total rate at most \(CN\). Doob's inequality
in each of \(O(R)\) coordinates makes the primitive
low norm at most \(N^{-1/8}\) uniformly over the
run with probability \(1-o(1)\). For high jumps
the rate times absolute weighted norm, including
all distant copies, is at most
\(C e^{-d I_0/4}W\) by the bounded per-parent
rates. The total variation of the high primitive,
including compensators, is then at most
\(e^{-\Delta/23}\) with probability \(1-o(1)\)
by Markov since \(d I_0\sim\Delta/4\) and \(K\)
is large. These estimates include any stopping
jump.

Propagate on every sliding interval \([u-U,u]\)
using \(D(v,u)P_{u-v}\), then apply \(\mathcal C\).
By \eqref{eq:weighted-prop}, the initial term is
bounded by \(C n^C R^{C_{14}} e^{-c C_{15}\Delta}\).
The exclusion correction costs \(C n^C U/N\).
The high jumps cost \(C n^C e^{-\Delta/23}\).
For low jumps integrate by parts against their
primitive. Both the projected kernel and its
time derivative have norm \(Cn^C\), by
\eqref{eq:weighted-prop}, bounded rates, and
boundedness of \(B+\lambda\) in the weighted norm.
Their contribution is at most
\(C n^C(1+U)N^{-1/8}\) simultaneously at all
endpoints. All scalar multipliers are bounded on
the claimed history, and this integration is pathwise.
Choose \(C_{15}\), then \(K\) large, using
\(\log R=\log n+\log\Delta\) and
\(\Delta=o(\log N)\). Summing gives
\eqref{eq:uniform-background}.

Synchronize each motion channel and each positive
copy destination at the lesser of its two rates,
and use the excess rates separately. Let \(Z\)
be the raw site-count difference and
\(H=\sum_{i>0}t^i|Z_i|\), so \(\|Z\|_\theta\le2H\).
Stop at failure of \eqref{eq:uniform-background}
in either marginal, including immediate failure.
Before the stop, \(q'_X\le\lambda_c-c/n^2\)
and \(\|\mu_Y\|_\theta\le Cn\).
A residual motion decreases the discrepancy at its
departure site, and increases it by at most one
at the destination. The residual copy rate at a
positive site \(i\) is bounded by
\(q'_X|Z_i|+b'|Z_0|\mu_{Y,i}\).
Since the positive sum of weighted discrepancies
loses mass at the wall, its drift is at most
\(-c H/n^2+Cn|Z_0|\). Thus with
\(G(u)=\E[H_u\one_{u<\tau}]\) and
\(A_0(u)=\E[|Z_0(u)|\one_{u<\tau}]\),
\begin{equation}
 G(u)\le e^{-cu/n^2}H_0+
    Cn\int_0^u e^{-c(u-v)/n^2}A_0(v)\dd v .
 \label{eq:unsigned-long}
\end{equation}
Killing at \(\tau\) can only help this estimate.

The exact signed drift is
\(Z B_{b'}+q'_X Z+b'Z_0\mu_Y=Z\mathcal A+E\)
with \(E\one=0\) and
\(\|E\|_\theta\le C(e^{-\Delta/32}+n/N)H\).
The total unmatched rate is \(O(H)\) and its
sum weighted by \(t^k\), for larger jump index
\(k\), is \(O(nH)\). Take \(j_*=
\lfloor L/400\rfloor\) and a block of duration
\(B_0=C_{16}n^2\elln\). Write
\(G_* =\sup_{u\le B_0}G(u)\). To bound
\(A_0(u)\) propagate the signed drift to the
wall using the deterministic projected semigroup
in \eqref{eq:weighted-prop}. For jumps with
\(k>j_*\), the \(s_-\) norm saves
\(e^{-j_*/(4n)}\) against the weighted rate.
Charge both absolute jumps and their compensators.
For lower jumps use the stopped martingale square
bound with the deterministic kernel, bounding
each propagated wall component by
\(Cn t^{j_*}\). In both calculations apply the
formula on survival at the observation time, using
martingales stopped through the stopping jump before
dropping the survival condition. This gives
\begin{align}
 A_0(u)\le{}& Cn e^{-cu/n^2}H_0+
 CnB_0(e^{-\Delta/32}+n/N)G_* \\
 &+Cn^2 B_0 e^{-j_*/(4n)}G_*
     + Cn N^{1/400}\sqrt{B_0 G_*}. \notag
\end{align}
When \(H_0\ge N^{1/100}\), the last term
is at most \(n^{-40}(H_0+G_*)\) for large
\(N\). As \(j_*/(4n)\sim\Delta/1600\), choose
\(K\) so the middle errors cost \(n^{-40}G_*\).
Substituting in \eqref{eq:unsigned-long} gives
\(G_*\le Cn^4 H_0+Cn^{-37}(H_0+G_*)\) and
\[
 G(B_0)\le Cn^4 e^{-c' B_0/n^2}H_0
                  + Cn^{-37}(H_0+G_*).
\]
The convolution of the two exponentials is bounded
by halving the smaller decay coefficient.
Absorb and choose \(C_{16}\) large. This proves
\(G(B_0)\le H_0/4\) uniformly over eligible pairs.
Iterate for at most \(C_{17}R\) blocks, killing the
calculation at background failure or a block
endpoint with \(H\le N^{1/100}\). The initial
\(H\) at the end of the wait is at most \(CnN\)
by \eqref{eq:uniform-background}, so the probability
of remaining active tends to zero by the geometric
bound. The marginal background failure along the
entire run is \(o(1)\) by the estimates from the
original starts. We have reached a pair with
\(H\le N^{1/100}\) and \eqref{eq:uniform-background}
with probability \(1-o(1)\).

\subsection{A comparison with a forced sweep}\label{sec:sweep}
At such a pair, integrality confines discrepancies to
\(j\le j_{\textrm{max}}=\lfloor L/50\rfloor\), and
\(|Z_j|\le N^{1/100}t^{-j}\) on positive sites.
Both configurations initially have
\(t^j\mu_j\ge c e^{-\Delta/100}\) through
\(j_{\textrm{max}}\), by \eqref{eq:uniform-background}
and the formula for \(\nu_j\).
At zero the lower bound is constant.
The following argument will also be used for
pairs with \(j_{\textrm{max}}\le L/2\),
\(|Z_j|\le N^\gamma L^C t^{-j}\) up to that cap,
\(|Z_0|\le N^\gamma L^C\), \(\gamma<1/2\) fixed,
and count lower bounds \(cN t^{-j}/D_*\) there,
where \(D_*\) is either bounded or
\(e^{\Delta/100}\) in the smaller-cap case.

Run the first chain truly over one unit and impose
its jumps on an auxiliary second chain. Sweep
the sites from \(j_{\textrm{max}}\) down to 1 during
equal successive subintervals. At site \(j\) add
nearest-neighbor transfers in the second chain
in the direction clearing the difference,
at rate \(R^3(1+C N^\gamma L^C t^{-j})\) until
the difference there vanishes. The number of
transfers required is at most the summed upper
tail of the initial differences, hence at most
\(C N^\gamma L^C t^{-j}\). The same bound holds for
the discrepancy at each site during the sweep
by the geometric sum. The budget of extra jumps
has mean at least a fixed multiple of \(R^2\)
times the required transfers plus one.
Poisson lower tails over all stages give
agreement with probability \(1-o(1)\), except
if a shortage intervenes. Revert to true laws
if either count in the sweep region falls below
a sufficiently small fixed fraction of the
lower bound. The first chain has that lower
bound throughout the unit with probability
\(1-o(1)\) by a Chernoff bound. A fixed fraction of
the labels initially at each site have no own
motion or potential killing clock in the unit,
independently by label. The discrepancy is
negligible relative to that count. Thus reversion
has probability \(o(1)\) under the auxiliary law.

To compare endpoints use separate motion and
positive copy channels, omitting null events
only for the site-count law. Before reversion
let \(r_c\) denote the total joint-past rate
in a second-chain channel, and \(s_c\) its
true rate at that chain's configuration. The
supports agree because of the shortage stop
and equality at high sites. Reweight every joint
transition in channel \(c\) by \(s_c/r_c\),
leaving channels with common zero rates absent.
This defines a second joint law with true
second marginal. The first marginal in the
auxiliary law is true. By the jump likelihood,
the relative entropy of the auxiliary joint
law with respect to the reweighted one is
at most
\[
 \E_{\rm aux}\int_0^1\sum_c
     (r_c\log(r_c/s_c)-r_c+s_c)\dd u
 \le \E_{\rm aux}\int_0^1\sum_c(r_c-s_c)^2/s_c\,\dd u.
\]
The formula follows by summing the log of each
jump rate ratio and the integrated holding
rate difference. Stops and stage boundaries
are common path functionals. Rates are bounded
at fixed \(N\). Motion rate changes cost at most
\[
 C R^C D_*\sum_{j\le j_{\textrm{max}}}
      \frac{(1+N^\gamma L^C t^{-j})^2}{N t^{-j}} .
\]
For copies the discrepancy in rates is at most
\(C(|Z_j|+|Z_0|\widetilde Y_j/N)\), where
\(\widetilde Y_j\) is the second site count,
and the true rate is comparable to
\(\widetilde Y_j\) when positive because the
wall count is bounded below by a fixed fraction
of \(N\). The first term has the same low-site
cost and the second term sums over all sites to
\(C|Z_0|^2/N\). In both specified cases the total
is \(o(1)\) since \(j_{\textrm{max}}\le L/2\),
\(2\gamma<1\) and \(D_*=N^{o(1)}\).
Pinsker's inequality and auxiliary agreement then
bound the total variation distance of the two
true endpoint kernels by \(o(1)\).
At the observed pair one can take a maximal
coupling of the true endpoints and pad after
agreement. This completes the overlap proof at
\eqref{eq:longB}. The coupling of the past
configurations is used only to locate the pair
at which the true kernels are compared.

\section{True endpoint overlap in the Robin window}\label{sec:robin-overlap}
\begin{proposition}\label{prop:robin-overlap}
In (I), \eqref{eq:overlap-assumptions} holds at
\(B_N=Cn^3\) with \(W=\sqrt S\).
\end{proposition}

Here assume (I), \(n=L\), and put
\[
 h_0=1+n(b-b_*)_+/w,\qquad r_i^0=1+(h_0-1)i/n,\qquad
 L_0=nh_0,\qquad M_0=nL_0 .
\]
In this section \(P_*\) in upper estimates denotes a fixed
power of \(\elln\), including a multiplicative constant,
and may change from line to line.

\subsection{Entrance and strip kernels}
The startup estimate for \eqref{eq:delayed-drift} is
\(\E W_u\le e^{C n}W_0\) for \(u\le U+n^2\).
To see this, use the adjusted log of the reflected
\(g\) in \eqref{eq:delayed}, whose relative residual
is nonnegative. It gives
\(e^{A(Q_u-Q_s)}\le C\max g\,e^{k_g(u-s)}\)
on all terminal subintervals except with probability
\(e^{-n^{10}}\). This follows from concentration of
its adjusted logarithm with the deterministic
\(P_g\le\max g/N\) bound. Apply at integer starts and
round down by monotonicity. Bound old and new
excursions as in the proof of \eqref{eq:seed}, now
paying for \(\max g\le N\) and
\(e^{(k_g-\lambda_c)(U+n^2)}\le P_*\).
Cauchy--Schwarz using the generator bound at failure
costs exponentially little. With
\(U=J_0 n^2\), \(J_0=\lceil C\log n\rceil\), induction
in \eqref{eq:delayed-drift} for each offset in
\([0,n^2)\) gives the majorant
\(Cn^{M'}+e^{C'n-cj}W_0\) at block index \(j\).
Indeed \(\rho e^c+e^{-n^8+c(J_0+1)}<1\).
This gives the all-state drift with a fixed
additive exponent \(M\) after a burn of \(C n^3\),
and a polynomial moment bound at every subsequent
deterministic time from the small set.

We give strip estimates for integer lengths
\(l\in[.39n,n+C\log n]\). Use the rate \(b'=Nb/(N-1)\)
at zero and kill at \(l\). Write
\(P_v^l=e^{v(B_l+k_R)}\),
\(G_v^l(i,j)=t^{j-i}P_v^l(i,j)\),
\(p_i^l=\min(r_i^0/h_0,(l-i)/n)\), and
\(g_i^l(v)=\sum_j G_v^l(i,j)t^{-j}\).
All estimates in this paragraph apply up to
\(C' n^2\elln\) for fixed \(C'\).
For \(v\in[C_0 n^2,4C_0 n^2]\), \(C_0\) sufficiently
large and fixed, \(G_v^l(i,j)\asymp p_i^l p_j^l/n\).
The upper bound continues at larger times in the
interval. At macroscopic separation
\(|i-j|\ge c n\), the same upper bound with a
factor \(P_*\) holds for all times, and that kernel
is smaller than any prescribed inverse power
before \(n^2/(C_1\log n)\) if \(C_1\) is chosen
large. We also use
\begin{align}
 \int G_v^l(i,j)\dd v&\le P_*\min(n,l-i,l-j),&
 \int\sum_j G_v^l(l-1,j)\dd v&\le P_* n,\\
 \sup_v g_i^l(v)+\int |(g_i^l)'(v)|\dd v
 &\le
 \begin{cases}
 P_* /((i+1)r_i^0),& i\le .16n,\\
 P_* (l-i)/M_0,& i>.16n .
 \end{cases} \label{eq:wallkernel}
\end{align}
The latter bound for \(i=l-1\) is
superpolynomially small at early times in the same
sense for the value of the kernel.

Here are details of these estimates. The first mode
before normalization is comparable to \(n p_i^l\)
by Section~\ref{sec:shot}, with the Robin parameter
rescaled by \(l/n\) in a compact interval of length
ratios. Its norm is of order \(n^{3/2}\). The gap
is at least \(c/n^2\), and domain monotonicity at
the largest allowed length and
\eqref{eq:length-shift} bound its shifted eigenvalue
by \(C\elln/n^3\). Changing \(b\) to \(b'\) costs
\(O(1/N)\) by the quadratic form. By interlacing
after deleting zero, the real low angles at index
\(m\) have size \(O(m/n)\), with eigenvalues bounded
above by \((C-cm^2)/n^2\). The sine from the right
has norm comparable to \(\sqrt n\) for angles
at least \(c/n\) bounded away from \(\pi\).
At the left end the ghost equation bounds its
height by \(C\min(1,m/h_0)\), and going \(i\) sites
right adds \(Cim/n\). The right boundary gives the
other distance factor, so normalized modes are
bounded by \(C n^{-1/2}\min(1,m p_i^l)\). The
near-zero or hyperbolic first mode is bounded
by its shot. Frequencies bounded away from zero,
including any exceptional bottom mode, cost
\(Ce^{-cv}\) in operator norm, also for the time
derivative. This proves the two-sided estimate by
dominance of the positive first mode and the gap.
It also gives for \(1\le v\le n^2\), \(d_v=\sqrt v\),
\[
 |G_v^l(i,j)|+v|\partial_vG_v^l(i,j)|
 \le C d_v^{-1}\min(1,np_i^l/d_v)\min(1,np_j^l/d_v).
\]
For larger times use \(d_v=n\) and allow a
polynomial in \(\elln\) in the derivative bound.
Integration with one right factor gives the
Green integrals. Row sums are bounded up to
\(n^2\) by domination by the reflecting symmetric
walk at zero with positive potential at zero of
size at most \(C/n\) and a bulk shift \(C/n^2\).
The diagonal return kernel is \(O((1+v)^{-1/2})\)
by the reflection formula. Duhamel's series for
the potential on intervals of length \(c n^2\)
is geometric for small \(c\). Iterate a fixed
number of intervals. For later times use the
first-mode bound. The same exponential conjugation
as in Section~\ref{sec:feedback} bounds the
short-time kernel by
\(C e^{-c\min(|i-j|,|i-j|^2/v)}\), also for its
derivative by the equation. For \(g_i^l\) truncate
the output sums past \(C'\log n\) by the
geometric factor. Use the short-time bound
through \(i^2/(C\log n)\) if \(i\gg\log n\).
For later times, use the left output factor
\(\min(1,n/(h_0\sqrt v))\) up to \(P_*\),
and the right input factor for macroscopic \(i\).
The resulting dyadic derivative integrals are
bounded by \eqref{eq:wallkernel}, including
\(i=O(\log n)\) by polylogarithmic slack. This
also proves the separated kernel bounds up to
the final time interval.

\subsection{A comparison history for both marginals}
After the burn run a deterministic enlarged interval
of length \(C n^3\), reserving space for waits and a
uniform independent shift in an interval of length
\(n^3\). With probability \(1-o(1)\) the two cloud
moments \(S\) stay below \(n^{C_{18}}\) throughout.
Indeed \(\E_x\sup_{u\le1} S_u\le C S_0\), by summing
positive jumps, so \(\E_x\sup_{u\le1}\sqrt{S_u}\le
C\sqrt{S_0}\). Sum over units using the drift.
Choose the upper margin in \(J\) after this moment
exponent so the support stays below \(J-2\).
The delayed upper rate estimate gives, outside
a further negligible event, \(q'_X,q'_Y\le q_{\rm up}
=k_R+C\elln/n^3\) throughout. Here the two rates
are the empirical wall fractions multiplied by \(b'\).
Use the long and short shots \(f,g\) from
Section~\ref{sec:feedback}, increasing the lower
margin to arbitrary polynomial precision.
Stop at failure of the moment, support or upper
rate bounds. The log identities, integrated through
the stop, give for both marginals
\begin{equation}
 \E\int (P_f+R_g+|q'-k_R|)\dd u\le C\elln,\qquad
 P_g\le n^{-D_4}.
 \label{eq:historyloss}
\end{equation}
In detail \(q_{\rm up}-q'\ge0\), the relative
Dirichlet residual vanishes on the support, and
\(D_f\ge cP_f\). The log endpoints cost
\(O(\elln)\) by the moment and the bounded exit
jump. Integrating its log equation pays for the
flux deficit and \(D_f\). Subtracting the
two log equations pays for \(R_g\). The raw log
bracket is bounded by \(C(P_f+1/N)\) or
\(C(P_g+1/N)\), by adding the death martingale
to the adjusted logarithm. These are stopped
bounds before restricting to complete histories.

Partition the enlarged interval into deterministic
cells of width \(U_0=C n^2\log n\). Define
\(\eta_0=n^{-1/40}\). Discard the first cell and
cells where the preceding cell together with
the cell costs more than \(\eta_0\) in
\eqref{eq:historyloss}, or the stopped log
ratio martingale oscillates by more than
\(\eta_0\) there, or the backward quotient
\(f\)-test for \(g/f\) over the predecessor
misses its martingale increment by more than
\(\eta_0\). The expected number discarded for
either chain, before global failure, is
\(O(\elln\eta_0^{-2})\) by Doob and the bounded
overlap of intervals. The vector of stopped
\(g\)-share martingales has negligible
oscillation in total absolute norm over the
whole run by coordinate Doob and the
deterministic bound on \(P_g\).
On the retained cells the projected
\(g\)-share row is within \(O(\eta_0)\) of its
squared-mode law in absolute mass.
To verify the uniform assertion, propagate
from \(U_0\) earlier at every observation.
The semigroup mixes by the gap and lower
mode bound, and the extra projected source
has total norm at most \(C R_g\), by the
quotient formula in Section~\ref{sec:feedback}.
Integrating by parts against the primitive
martingales costs at most \(C(1+U_0)\) times
their norm since the transformed generator
is bounded. Use \(m_g K_v^g(1/g)\) with the
source and damping argument of
\eqref{eq:massnorm} to obtain
\(\mu(g)/m_g=1+O(\eta_0)\). At the cell's
left endpoint the single backward \(f\)-test
gives \(\mu(g)/\mu(f)=\sigma_f(g/f)+
O(\eta_0)=1+O(\eta_0)\), by mixing and the
shot comparison below \(J-\sqrt n\).
The log-ratio drift and its martingale
extend this throughout the cell.
Below \(J-\sqrt n\) both shot ratios and
normalizations agree to \(O(\elln^C/\sqrt n)\),
and the omitted squared-mode mass is
\(O(n^{-3/2})\). By positivity on the
complement we have
\begin{equation}
 \mu(f)/m=1+O(\eta_0),\quad
 \|\eta_f-\sigma_f\|_1=O(\eta_0),\quad
 \sum_{.08n\le j\le .12n}t^j\mu_j\ge cL_0
 \label{eq:goodcell}
\end{equation}
on retained cells. Since \(f_j/m\asymp
t^j(J-j)/M_0\) above \(j_0=\lfloor n/5\rfloor\),
the high weighted mass there is bounded by
\(C M_0(n^{-1}+\eta_0)\).
Here \(\sum_{j>j_0}\sigma_f(j)/(J-j)=O(1/n)\)
by the taper, and the error uses total
absolute mass.

With probability \(1-o(1)\) at most
\(n^{.07}\) cells are discarded by Markov.
Choose an independent uniform initial
comparison time in the reserved interval.
Conditional on the continuous lesser-rate
path and its discarded cells, the chance
that the first \(n^{2.9}\) units plus a
preceding \(O(U_0)\) touch a discarded cell
is \(O(n^{.07}(n^{2.9}+U_0)/n^3)=o(1)\).
In this initial comparison interval
\(\sum_{j>j_0}t^j\mu_j\le L_0 n^{1-\kappa}\)
with \(\kappa=1/400\). On the full run at
most \(O(n^{.07})\) enlarged blocks of length
comparable to \(U_0\), with bounded overlaps,
touch discarded cells. All compensators below use the observed history at the current time.

We need coarse estimates even during discarded
cells. An independently shifted mesh of spacing
\(n^3/\log^2 n\) misses all discarded cells
at its mesh points with probability \(1-o(1)\).
Include one preceding point. Between mesh
points the discounted \(\mu(f)\) is a
nonnegative supermartingale up to the
support and rate stop, with deterministic
discount \(C\elln/n^3\). Apply its maximal
inequality on the starting-state test
\(\mu(f)\le2m\), and sum over mesh points.
For any fixed \(\epsilon_2>0\), this gives
\(\mu(f)\le m n^{\epsilon_2}\) throughout
with high probability, absorbing constants
by taking the maximal threshold slightly
smaller. The global integrated losses in
\eqref{eq:historyloss} can be bounded by
\(P_*\) by Markov.

Cut at \(I+1\). In conjugated coordinates
the incoming source is \(w t^{I+1}\mu_{I+1}\)
at \(I\), whose time integral is at most
\(C M_0 n^{\epsilon_2}\int R_g\).
The coordinate bracket rate is bounded
by \(C(t^j/N)\sum_{|i-j|\le1}t^i\mu_i+C/N\)
for \(j\le I\). Thus the primitives are
negligible to any needed polynomial
precision by the lower margin in \(I\),
Doob, and the coarse moment stop.
Use pathwise integration by parts in
the mild equations, with the realized
scalar \(\exp\int_v^u(q'-k_R)\) whose
upper bound and total variation are
polynomial over the time of these tests.
From \(C_0n^2\) before each interval
the old shot moment is at most
\(CL_0 n^{\epsilon_2}\) because
\(p_i^{I+1}\le C U_J(i)/n\).
The kernel bounds give
\begin{align}
 t^j\mu_j&\le n^{2\epsilon_2}r_j^0
                     &&(j\le j_0),\\
 \int t^l\mu_l&\le M_0 n^{2\epsilon_2}
                     &&(.39n\le l\le I),\\
 \int\sum_{j\le I}t^j\mu_j&\le n^2 L_0 n^{3\epsilon_2}.
 \label{eq:coarserobin}
\end{align}
The integrals are over intervals of
length \(O(n^2\elln)\).
For the first inequality the separated
kernel from \(I\) is bounded by
\(P_* r_j^0/M_0\). For the second use
the first-mode bound on the old term
and the integrated Green bound from the
right end on the source. For the last
sum the same first-mode bound on the old
term and the row integral \(P_*n\)
on the source suffice. Polynomial losses
\(P_*\) are absorbed in the slack powers.
On blocks whose enlarged intervals are
retained, the same propagation with
nonnegative source dropped gives
\(t^j\mu_j\ge c r_j^0\) for
\(0\le j\le .53 n\). In fact the bulk
mass at a time \(C_0 n^2\) earlier
is at least \(cL_0\) by
\eqref{eq:goodcell}, the first-mode
kernel lower bound gives the claim,
and the scalar is bounded below by
the loss bound on that enlarged interval.
All conclusions concern a continuous
uninterrupted lesser-rate coupling.

\subsection{Two discrepancy cutoffs}
We work in raw counts \(X,Y\) with
\(x=X/N,y=Y/N,z=X-Y\) and use
\[
 \mathcal H(z)=
   \max_{0\le l\le j_0}\frac{\sum_{j\le l}t^j|z_j|}
                                 {(l+1)r_l^0}
       +\frac{1}{L_0}\sum_{j>j_0}t^j|z_j|.
\]
Suppose \(\mathcal H(z)\le H\) with
\(N^{.46}\le H\le N n^{C_{19}}\),
the upper bound available from the coarse
histories. Set
\[
 l=\lfloor\log_t H-C_{20}\log n\rfloor,\qquad
 d_1=\min(J,\lceil\log_t H+C_{21}\log n\rceil).
\]
Choose \(C_{21}\) large, then \(C_{20}\)
large so \(l<I-C\log n\). Both margins
are fixed. Then \(l\ge .39n\) and
\(d_1-l=O(\elln)\). By integrality and
the initial norm there is no initial
discrepancy at or beyond \(d_1\).
Let \(Z_i=t^i|z_i|\). Above \(j_0\)
and before a crossing of the upper cap,
the unsigned drift bound is
\begin{equation}
 \calL Z_i\le w\Delta_{\textrm{d}} Z_i+
      (q'_X-\lambda_c)Z_i+C|z_0|t^i y_i,
                         \quad j_0<i<d_1 .
 \label{eq:unsigned-robin}
\end{equation}
Here \(\Delta_{\textrm{d}}\) is the discrete
second difference with actual lower
boundary value \(Z_{j_0}\) and zero upper
value. The bound follows by decreasing
the departure discrepancy at every
unmatched motion, and by the copy split.
The rates of upper crossings are bounded
by \(C|z_{d_1-1}|\) and
\(C|z_0|y([d_1,\infty))\). The latter
includes direct copies of any shared high
particle.

For the signed equation below \(l\),
define \(1+D(v)=\exp\int_0^v(q'_Y-q'_X)\),
\(D_*=ND\), \(U=(1+D)X-Y\).
All times are measured from the block start.
The total is \(D_*\) and
\(|D_*'|=b'(1+D)|z_0|\).
Writing \(e=\delta_{l-1}\) for the entrance row,
the exact signed equation is
\begin{equation}
 \dd U_{<l}=U_{<l}(B_l+q'_Y)\dd v+
     \beta e[D_*y_l+(1+D)z_l]\dd v+\dd\mathcal M .
 \label{eq:signed-robin}
\end{equation}
The first population's common scaling removes the
rate difference below the cap. The marginal
\(y\) has the same killed equation with source
\(\beta y_l e\). For a block of maximum
duration \(C n^2\log n+n^2\), stop at
observable coarse history failures, crossing
of \(d_1\), \(1+D\) leaving \([1/2,2]\), or
\(\max_i Z_i+|D_*|>n^{C_{22}}H\).
We also stop when the coarse bound
\begin{equation}
 \sum_{j_0<i<d_1} t^i y_i\le L_0 n^\gamma
 \label{eq:upper-bg}
\end{equation}
fails, using \(\gamma=1-\kappa\) in the
initial interval and \(\gamma=1/3\) when
\(d_1\le n-n^{.8}\). The initial bound
was proved by the shifted comparison.
The second comes from \(\mu(f)\le m n^{\epsilon_2}\)
and the taper at distance at least \(cn^{.8}\).
Take \(\epsilon_2\le10^{-6}\).

Below \(l\) the conjugated primitive of
\(\mathcal M\) is bounded by any specified
\(n^{-D_5}H\) with exceptional probability
smaller than any specified inverse power.
Indeed at coordinate \(i>0\) the rate
of squared unmatched jumps is bounded by
\[
 C t^i(Z_{i-1}+Z_i+Z_{i+1}+|z_0|t^iy_i).
\]
At zero use \(C(\sum|z_i|+|z_0|)\),
including the distant copies.
Common jumps are multiplied by \(D\),
with squared rate at most \(P(n)D^2Nt^i\)
for a fixed polynomial \(P(n)\) by the
marginal mass bound. After division by
\(H^2\), the \(\ell^2\) bracket bounds cost
a fixed polynomial times \(t^l/H+t^l/N\).
Choose \(C_{20}\) after \(C_{22}\) and
the desired precision, and use Doob and
a union bound. The same argument gives
arbitrary polynomial precision for the
marginal noise. Include these primitive
bounds in the stop, allowing the exit
jump in estimates. Kernel factors and
their derivatives cost only polynomials
in the mild equations by the strip
bounds and the upper bound on the
forward scalar. Perform integration by
parts pathwise.

Use the positive kernel
\(P_{s,v}=P^l_{v-s}\exp\int_s^v(q'_Y-k_R)\)
and entrance kernel \(K(s,v)=\beta y_l(s)eP_{s,v}\one\).
On the stopped interval
\(\int_u^v K(s,v)\dd s\le 1+n^{-40}\) on
every subinterval, by propagating \(y\),
discarding the nonnegative initial
term and using the primitive bound.
The last \(n^2/(C_1\log n)\) units cost
at most \(n^{-40}\) by separation and
the coarse moment. Split the block into
\(O(\elln^2)\) slices of that size.
For forcing bounded by 1 the new
running supremum of the positive
renewal solution is bounded by
\((1+(1+n^{-40})\,\text{old supremum})/(1-n^{-40})\).
This bounds the Volterra inverse by \(P_*\).

Let \(A_1=M_0^{-1}\int^{\rm stop} Z_l\).
Summing \eqref{eq:signed-robin} below \(l\) gives
\begin{align}
 D_*(v)={}&z_{<l}(0)P_{0,v}\one
 +\int_0^v K(s,v)D_*(s)\dd s\notag\\
 &+\int_0^v \beta(1+D(s)) z_l(s)eP_{s,v}\one\,\dd s
 +O(n^{-30}H). \label{eq:renew-robin}
\end{align}
The mass term on the left before replacing it by \(D_*\)
is \(U_{<l}\one\). At every time before the stop,
\[
 |U_{\ge l}\one|
 \le (1+|D|)\sum_{i\ge l}|z_i|
               +|D_*|y([l,\infty))
 \le C n^{C_{22}}H(1+n^{C_{18}})t^{-l}.
\]
The last bound uses the discrepancy cap and the coarse moment
bound. Including the stopping jump changes the bound by at
most a constant in unweighted units. Since \(l\ge .39n\) and
\(H\ge N^{.46}\), even after integration over the full block
this is smaller than any fixed inverse power times \(H\).
The propagated primitive costs \(n^{-30}H\) by the chosen
precision. Both errors are measured relative to \(H\).
Equation \eqref{eq:wallkernel} and
dyadic summation in the initial discrepancy
norm give bounds \(P_* H\) on the
initial forcing and its integrated
absolute derivative. Indeed for low
sites sum \(|t^iz_i|/((i+1)r_i^0)\)
by dyadic bins, and for macroscopic
sites use \(\sum Z_i\le C L_0 H\)
and the bound \(P_*n/M_0\).
The direct boundary forcing costs
\(P_* A_1\) in both bounds by
\eqref{eq:wallkernel} at \(l-1\),
including the time diagonal.
The scalar derivatives pay for the
integral of \(|q'_Y-k_R|\le P_*\)
on the coarse history.
For the renewal term the integrated
absolute output derivative costs
\(P_* M_0^{-1}\int t^l y_l\)
times \(\sup|D_*|\), by the same entrance
kernel bounds. To estimate the mass derivative take
the mild row \(W_0^o\) in
\eqref{eq:signed-robin} omitting its
martingale with all realized forcing
fixed. Its mass derivative minus \(D_*'\) is
\[
 q'_Y(W_0^o\one-D_*)-b'(W^o_{0,0}-U_{i=0})
       -\alpha W^o_{0,l-1}
       +\beta[D_*y_l+(1+D)z_l].
\]
It is negligible in absolute integral
relative to \(H\) by the primitive
bound and the cutoff bound. The small
amount at site \(l-1\) also follows from
localization in conjugated coordinates.
This proves
\begin{equation}
 \sup|D_*|\le P_*(H+A_1),\qquad
 \int|z_0|\le P_* n^{2\epsilon_2}(H+A_1).
 \label{eq:wallcost}
\end{equation}
Mild propagation to \(j_0\) likewise
bounds
\begin{equation}
 \int Z_{j_0}\le P_* n^{2\epsilon_2} M_0 (H+A_1).
 \label{eq:lowerentrance}
\end{equation}
Use the Green bound \(P_* n\) for
the initial conjugated mass \(CL_0H\),
the integral of the separated kernel
\(P_*\) for the direct entrance at
\(l-1\), and positivity to bound the
\(D_* y_l\) term by \(\sup |D_*|\)
times the marginal solution with negligible
primitive error. Then subtract \(D_* y\)
and use \eqref{eq:coarserobin}.

\subsection{Contraction before selection}
On the interval \((j_0,d_1)\), replace the
shift in \eqref{eq:unsigned-robin} by
\(\Lambda=w\pi^2/n^2+C\elln/n^3\).
The Dirichlet length is at most \(.81n\),
so its positive inverse
\((-w\Delta_{\textrm{d}}-\Lambda)^{-1}\)
is bounded by a constant times the
unshifted Green matrix. This follows
from the sine formula for the tridiagonal
inverse. The angle \(\omega\) defined by
\(2w(1-\cos\omega)=\Lambda\) obeys
\(\omega(d_1-j_0)<.82\pi\), and each
product of sines is bounded by the
product of the corresponding distances
after dividing by the end sine and
one-step sine. For the set \([l,d_1)\)
the sum of inverse entries over target
sites is bounded by \(P_*\), and from
the entrance \(j_0+1\) it is bounded
by \(P_*/n\). Dynkin's formula up to
the stop with this test, discarding
its nonnegative terminal value, gives
\[
 \E\int\sum_{l\le i<d_1} Z_i\le
 P_*\left(L_0H+n^{-1}\E\int Z_{j_0}
            + L_0 n^\gamma\E\int|z_0|\right).
\]
Divide by \(M_0=nL_0\) and substitute
\eqref{eq:wallcost}--\eqref{eq:lowerentrance}.
Absorb the factor \(P_* n^{-1+\gamma+2\epsilon_2}\)
on the right. Thus
\begin{equation}
 \E A_1\le n^{-\kappa/2}H,\qquad
 \E\int\sum_{l\le i<d_1}Z_i\le n^{-\kappa/2}M_0H .
 \label{eq:bandcost}
\end{equation}
If \(d_1<J\), the integrated crossing
rates are at most \(n^C H t^{-d_1}\)
in expectation, using the moment
bound for the direct-copy term.
The margin \(C_{21}\) makes this
\(o(n^{-5})\). At \(J\) charge support
failure once over the whole history.

To close localization, test the whole upper
interval in \eqref{eq:unsigned-robin}
by \(\cos(\omega(i-(j_0+d_1)/2))\),
which is bounded below and solves the
shifted equation with positive boundary
values. Truncating the upper boundary to
zero can only decrease the upper drift.
Keep the terminal term in Dynkin's
formula through the exit jump. It yields
\(\E\sum_{j_0<i<d_1} Z_i(\tau)\le
n^C H\) at the stop or end, by the same
entrance and source bounds. Below \(l\),
the mild equation and \eqref{eq:wallcost}
give the same kind of bound pathwise on
\(A_1\le n^7 H\), whose complement is
\(o(n^{-5})\) by \eqref{eq:bandcost}.
The exponents here are independent of
\(C_{22}\), so choose it large to
close the polynomial stop by Markov.
The primitive precision is chosen after
this exponent. If \(H\le N n^{-12}\),
the bound \eqref{eq:wallcost} on this
event rules out the scalar stop. If
\(H>N n^{-12}\), the scalar stop implies
the enlarged block failed the regular
rate integral bound. On such an irregular
block the trivial upper norm bound
\(N n^{C_{19}}\le n^{C_{19}+12}H\)
pays for the next norm. Other local
failures apart from the monitored global
history have probability \(o(n^{-4})\)
per attempted block.

On a regular unstopped extended block
use the positive time-dependent evolution
\(\mathcal R\) with generator on rows
\[
 u\longmapsto u(B_l+q'_Y)+\beta y_l(u\one)e .
\]
Propagate the baseline \(Y^o\) from
\(y_{<l}(0)\). The renewal inverse proves
\(|Y^o\one-1|+\max_{i<l}t^i|Y_i^o-y_i|
\le n^{-25}\). To see this, subtract
the marginal and baseline mild
equations, sum and use the inverse
on the small omitted mass and primitive
error. For the sitewise bound the
positive integrated entrance is
bounded by \(y_i\) plus negligible
error by the marginal equation.
The same precision can be increased
as needed by the fixed margins.

Put \(l_0=C_0n^2\) and
\(\varphi_i=t^{-i}h_0 p_i^l\).
On a regular block, over every duration
in \([l_0,3l_0]\) the direct propagation
of \(Y^o\) is comparable to
\(\varphi\) sitewise, by the two-sided
kernel estimates and
\(\sum_{i<l} t^i p_i^l Y_i^o\asymp L_0\).
The lower bound here comes from the
bulk mass and the upper from the
long-shot moment bound on regular
cells. Also \(\sum_i\varphi_i\asymp1\).
Let \(u(v)\) be the row propagated
from \(z_{<l}(0)\) by \(\mathcal R\).
After time \(l_0\) the ratios
\(u_i/Y_i^o\) are bounded by \(P_*H\):
the initial absolute row contributes
at most \(CH\varphi_i\), and its
propagated total is bounded by \(P_*H\)
from the renewal inverse. The entrance
term is then bounded by \(P_*H Y_i^o\)
by positivity.

For contraction over \([s,s+2l_0]\) the
ratios at the terminal site are positive
weighted averages of those at \(s\).
Define a probability \(\xi_j\) by
normalizing \(Y_j^o(s)t^j p_j^l\).
For times in \([s+l_0,s+2l_0]\) the
direct kernel alone contributes at least
\(c\xi_j\) to the coefficient of each
input ratio in the total ratio. At the
terminal site \(i\) it supplies at least
\(c\varphi_i\xi_j\) before division by
the baseline. Each entrance after
\(s+l_0\) inherits the total ratio
coefficient. All earlier parts of the
baseline equal the propagation of
\(Y^o(s+l_0)\) without later entrances,
bounded by \(C\varphi_i\). Hence every
terminal averaging row dominates the
same fixed positive multiple of \(\xi\).
Its oscillation contracts by a constant
factor. After enough \(O(\log n)\)
diffusive intervals the oscillation
is at most \(n^{-10}H\) throughout
the final interval of length \(n^2\).

Equation \eqref{eq:renew-robin} gives
\(|D_*-u\one|\le P_*(A_1+n^{-30}H)\).
Propagate the error in the signed
equation, keeping the product of
that bound and the marginal primitive
error. Subtracting \(D_*y\) gives at
the final times, below \(l\),
\[
 |z_i(v)|\le P_*(A_1+n^{-9}H)y_i(v)
     +C\int_0^v |z_l(s)|eP_{s,v}(i)\dd s
     +n^{-15}(H+A_1)t^{-i}.
\]
The second term in conjugated coordinates
is bounded by \(P_* A_1 r_i^0\) for
\(i\le j_0\) by separation. Its conjugated
absolute mass integrated over the final
interval is at most \(P_*nM_0 A_1\) by
the row Green bound. Observe at a
uniform random endpoint in the final
\(n^2\) units. Average the coarse
marginal norm below \(l\) using
\eqref{eq:coarserobin}. This costs at
most \(C n^{3\epsilon_2}\).
The omitted upper band costs at most
\(n^{-1-\kappa/2}H\) in expectation by
\eqref{eq:bandcost}. Thus, conditionally
at an actual block start,
\begin{equation}
 \E[\mathcal H(z_{\rm end})
             \one_{\rm regular,\ unstopped\ extension}]
              \le n^{-\kappa/3}H .
 \label{eq:contract-robin}
\end{equation}
More precisely, condition on the observed joint history
\(\mathcal G\) at the actual block start, including the two
states and the amplitude \(H\). Let \(B\) denote the regular,
unstopped event for the maximal continuation. Continue the
lesser-rate dynamics to the maximal duration for this estimate.
If \(D_{\rm end}\) is the independent endpoint offset, then
\[
 \E[\mathcal H(z_{D_{\rm end}})\one_B\mid\mathcal G]
  =\frac{1}{n^2}\int_{u_{\rm end}-n^2}^{u_{\rm end}}
       \E[\mathcal H(z_v)\one_B\mid\mathcal G]\,\dd v ,
\]
where \(u_{\rm end}\) is the maximal block length. The preceding
bounds came from stopped compensators given \(\mathcal G\).
The event \(B\) is inserted in the terminal estimate after
taking those compensators. In particular \eqref{eq:contract-robin}
bounds the probability of a bad contraction together with
regularity after applying conditional Markov's inequality.

\subsection{Iteration and exact agreement}
Run the lesser-rate coupling continuously and draw independent
durations for actual successive blocks. Use the ordinary
joint filtration enlarged by past endpoint offsets. The
localization stops in a block test current moment and rate,
the running integrals used in the coarse bounds, the caps,
and the stopped primitive tolerances. Test the grid and
enlarged-block regularity against the full continuation for
the terminal estimate only. Each new start decision uses
the preceding actual endpoint and its observed past.
A regular block
is one whose enlarged interval meets
only retained cells and satisfies the
regular rate integral bound. The marginal
estimates show that only \(O(n^{.07})\)
enlarged blocks are irregular with high
probability. Global failures are charged
once on the deterministic run.

Reset \(H\) to the observed norm with
floor \(N^{.46}\). Start from
\(H=N n^{C_{19}}\).
By \eqref{eq:contract-robin} and conditional Markov,
given the actual start history, the probability that the
extension is regular and unstopped and the actual endpoint
norm exceeds \(n^{-\kappa/6}H\) is at most \(n^{-\kappa/6}\).
Every unsuccessful step increases
\(\log H\) by at most \(C\log n\)
by the coarse localization. On
dyadic prefixes apply Markov to
the number of noncontracting regular
steps at fraction \(n^{-\kappa/12}\).
The total exceptional probability
is \(O(\log n)n^{-\kappa/12}\).
Use the initial bound of
\eqref{eq:upper-bg} for the first
\(\lceil n^{.87}\rceil\) blocks,
whose extensions fit inside
\(n^{2.9}\). Until a regular floor
hit, the prefix estimates yield
net descent of at least
\(c m'\log n\) after each
\(m'\ge n^{.87}\) attempts.
This exceeds the \(O(n^{.8}+\elln)\)
descent needed to keep
\(d_1\le n-n^{.8}\), justifying the
second bound of \eqref{eq:upper-bg}
up to the first alleged violation.
After at most \(C n/\log n\)
blocks the descent exceeds
\(\log(N^{.54}n^{C_{19}})\).
The same argument through
an irregular floor visit simply
charges a possible growth step.
Thus with probability \(1-o(1)\)
one reaches the floor with the
regular lower counts. The actual
switch is made on observing
\(\mathcal H(z)\le N^{.46}\) and
the lower counts, both tests of
the current pair. At such a pair
\(|z_j|\le C L_0 N^{.46}t^{-j}\),
and integrality confines differences
to \(j\le .48 n\). The lower
counts hold up to \(.53n\).
Apply Section~\ref{sec:sweep} with
\(\gamma=.46\), a bounded \(D_*\)
and sweep region up to \(.48n\)
to couple the true one-unit
endpoints. Padding after agreement
to a deterministic time
\(C n^3\) proves uniform constant
overlap, as required.

\section{True endpoint overlap at moderate inward lengths}
\label{sec:moderate-overlap}
\begin{proposition}\label{prop:moderate-overlap}
In (II) with \(\Delta\le K\log n\) for any fixed \(K\),
\eqref{eq:overlap-assumptions} holds with \(W=\mu(t^x)\)
at \(B_N=CR^3\log R\).
\end{proposition}

The all-state drift follows from
\eqref{eq:inward-drift}. Use the same argument as for
\eqref{eq:smallstart-history} to obtain a polynomial
bound \(S\le n^{D_6}\) with high probability
through the required run from the small set, since
\(R=O_K(n\elln)\). This exponent is chosen before
the following logarithmic margins.

\subsection{A signed kernel with an inward weight}
Let \(F_0=\lceil R+C_{23}\log n\rceil\), with
frequency \(iv_0\) and rate \(k=k_{F_0}\). Write
\[
 u_i=\frac{\sinh(v_0(F_0-i))}{\sinh(v_0 F_0)},\qquad
 h_i=\frac{\sum_{m\ge0}t^{-m}u_{i+m}}
                {\sum_{m\ge0}t^{-m}u_m}.
\]
The latter uses the signed continuation for the
geometric sums only. Summing the two exponentials
gives \(h_i=\sinh(v_0(F'_0-i))/\sinh(v_0 F'_0)\), where
\[
 e^{-2v_0F'_0}=e^{-2v_0F_0}
              \frac{1-t^{-1}e^{-v_0}}{1-t^{-1}e^{v_0}} .
\]
Thus \(F'_0=F_0-O(1)\). The cap \(J_1\) is allowed
to vary below \(R+C_{24}\log n\), with \(F'_0>J_1+1\).
Put \(\tau_0=t e^{-v_0}\), \(\lambda_0=2w(\cosh v_0-1)\),
and \(l_J=\log(2+J_1)\).
For column vectors on \(1,\ldots,J_1\) use
\[
 b_j^0=e^{-v_0 j}/j,\quad
 c_j^0=b_j^0(J_1+1-j)/J_1,\quad
 \mathfrak W(V)=\sum_j b_j^0 |V_j|.
\]
For raw tails of the two configurations, denote their
difference by \(D_i\). Let \(\nu_i\) be the empirical
tail of the second population and \(V_i=t^i D_i\).
Synchronize each motion channel and each positive
copy destination at the lesser rate. The signed
copy drift across cut \(i>0\) is
\(q'_X D_i-b'D_1\nu_i\), and the motion drift is
\(\alpha(D_{i-1}-D_i)-\beta(D_i-D_{i+1})\).
With the discrepancy confined to this cap the exact
equation is
\begin{equation}
 \dd V=[A_J V+(q'_X-k)V-\gamma_0 V_1 E]\dd u+\dd M,
 \quad E_i=t^i\nu_i-h_i,\quad
 A_J=L_J-\gamma_0 h e_1^\top ,
 \label{eq:moderate-signed}
\end{equation}
where \(L_J=w\Delta_D-\lambda_0 I_{\mathrm{mat}}\)
has zero exterior values, \(\gamma_0=b'/t\), and
\(e_1\) is the first unit column. Thus the drift
includes a negative rank-one term.

Here are the impulse estimates for \(P_u=e^{uA_J}\).
Set \(H_J=C_0 J_1^2 l_J\) and take \(C_0\) large,
depending on \(K\). Uniformly for the allowed caps,
\begin{align}
 \int_0^{2H_J}\bigl(|(P_u e_j)_1|+
                         J_1^{-2}\mathfrak W(P_u e_j)\bigr)\dd u
      &\le C_K l_J^7 c_j^0,\\
 \mathfrak W(P_u e_j)&\le J_1^{-6}b_j^0
                         \quad(u\ge H_J),\\
 \sup_{u\ge0}\|P_u\|_{2\to2}&\le C J_1^2 .
 \label{eq:impulse}
\end{align}
In addition, with \(r_*=n/\elln^{100}\) and
\(u_*=n^2/\elln^{206}\), for each fixed \(m_0\),
\begin{equation}
 \sup_{u\le u_*}|(P_u e_j)_1|
     \le e^{-v_0 j} n^{-m_0}\qquad(j>r_*/2).
 \label{eq:shortimpulse}
\end{equation}

To prove these estimates write \(M_1=J_1+1\) and let
\(\mathcal R\) reflect about the midpoint of the
interval. As \(h_0=1\) here and \(0<h_{M_1}<1\),
\[
 -L_J h=w(e_1+h_{M_1}e_{J_1}),\qquad
 H=w(-L_J)^{-1}(I_{\mathrm{mat}}+h_{M_1}\mathcal R),
 \qquad H e_1=h .
\]
Reflection commutes with \(L_J\) so \(H\) is symmetric
positive with norm \(O(M_1^2)\).
Regularize by \(H_\eta=H+\eta I_{\mathrm{mat}}\) with
\(\eta=c_0/M_1^2\), \(c_0\) small.
Under similarity by \(H_\eta^{-1/2}\) the perturbation
is \(-\gamma_0(a_1-b_1^*)a_1^\top\),
\(a_1=H_\eta^{1/2} e_1\),
\(b_1^*=\eta H_\eta^{-1/2}e_1\).
Its quadratic form is bounded by
\(\gamma_0\eta\|x\|_2^2/4\) by completing a square.
The smallest eigenvalue of \(-L_J\) is at least
\(\lambda_0+c/M_1^2\). Differentiating the squared
norm and undoing similarity gives
\begin{equation}
 \|P_u\|_{2\to2}\le C M_1^2 e^{-(\lambda_0+c'/M_1^2)u}.
 \label{eq:similarity}
\end{equation}
This implies the last two assertions in
\eqref{eq:impulse}, since \(1/b_j^0\) is polynomial in
\(J_1\) because \(v_0 J_1\le C_K l_J\).

For wall output put \(K_j(u)=(P_u e_j)_1\).
The Laplace transform at \(p=i\omega\) is
\(\widehat K_j=R_j/\mathfrak d\) with
\(R_j=[(p-L_J)^{-1}]_{1j}\) and denominator
\begin{equation}
 \mathfrak d
 =1+\gamma_0 w\sum_{m=1}^{J_1}
 \frac{\phi_m(1)^2(1+(-1)^{m+1}h_{M_1})}
      {\rho_m(p+\rho_m)} ,
 \label{eq:resolvent}
\end{equation}
where \(\phi_m(i)=\sqrt{2/M_1}\sin(\pi m i/M_1)\)
and \(\rho_m=\lambda_0+2w(1-\cos(\pi m/M_1))\).
This follows by rank-one inversion and the formula
for \(H\). The positive coefficients give a
quadrant bound. The denominator has modulus at
least \(1/\sqrt2\) times the sum of moduli.
Writing \(q_0^2=M_1^{-2}+\lambda_0+|\omega|\),
we obtain \(|\mathfrak d'/\mathfrak d|\le C/q_0^2\)
and \(|\mathfrak d|\ge c/q_0\) for small \(q_0\).
For the latter bound take odd modes between
\(q_0M_1\) and \(5q_0M_1\), of which there are
at least \(c q_0M_1\). On this range
\(\phi_m(1)^2\gtrsim q_0^2/M_1\),
\(\rho_m,|p+\rho_m|\lesssim q_0^2\), as needed.

Let \(d_j=M_1-j\). If
\(M_1^2(\lambda_0+|\omega|)\le1\), the
unshifted positive Green kernel gives
\(|R_j|\le d_j/(wM_1)\) and
\(|R'_j|\le C M_1 d_j\) using its square.
The latter follows by bounding its \((i,j)\)
entry by \(i d_j/(w M_1)\). Since
\(v_0J_1=O(1)\) there, this gives
\(|\widehat K_j|+q_0^2|\widehat K'_j|\le C c_j^0\).
Otherwise use the free column formula
\[
 R_j=\frac{e^{-j\kappa}(1-e^{-2d_j\kappa})}
            {w(1-e^{-2M_1\kappa})},\qquad
 \cosh\kappa=1+(\lambda_0+p)/(2w),\quad \Re\kappa>0 .
\]
For small \(q_0\), the square root at zero gives
\(\Re\kappa\ge c q_0\), \(|\kappa|\le Cq_0\),
\(|\kappa'|\le C/q_0\). Also
\(\cosh(\Re\kappa)\cos(\Im\kappa)=\cosh v_0\)
implies \(\Re\kappa\ge v_0\).
The denominator is separated from zero. By
differentiating,
\[
 |R_j|+q_0^2|R'_j|\le
 C e^{-j\Re\kappa}(1+jq_0)\min(1,d_j q_0).
\]
The differentiated image factor costs at most
\(C d_j q_0 e^{-c d_j q_0}\), and the denominator
is handled with \(M_1\) in place of \(d_j\).
Dividing by \(c_j^0\) after use of
\eqref{eq:resolvent} bounds the scaled expression
for \(\widehat K_j\) by
\(C e^{-j(\Re\kappa-v_0)}(1+jq_0)^3\):
use \(J_1\min(1,d_j q_0)/d_j\le2\)
on the left half and \(\le 2j q_0\) on the right.
For \(q_0\ge2v_0/c\) the exponential absorbs the
powers of \(j q_0\), and otherwise
\(j q_0=O(v_0J_1)\).
Off the small frequency range the column formula
gives \(|\widehat K_j'|\le C c_j^0/(1+\omega^2)\)
using \(|e^{-\kappa}|\le1-c\) on compact
frequency ranges and \(e^{-\kappa}=O(1/|\omega|)\)
at infinity, with derivative \(O(|\omega|^{-2})\).
Consequently \(\int |\widehat K'_j(i\omega)|\dd\omega
\le C(1+v_0J_1)^3 l_J c_j^0\).
Fourier inversion of \(uK_j(u)\) extended by zero
is justified by \eqref{eq:similarity} and bounds
\(u|K_j(u)|\) by this integral up to a constant.
Before \(J_1^{-C_K'}\) use \eqref{eq:similarity}
with \(C_K'\) large to pay for \(1/c_j^0\).
Integrating thereafter to \(2H_J\) gives
\(C_K l_J^5 c_j^0\).

For the weighted output, conjugating \(L_J\) by
\(e^{-v_0 i}\) in column convention gives a walk
with left and right rates \(we^{v_0},we^{-v_0}\),
killed at the ends. Its Green entry from \(j\) to
\(i\) is
\[
 e^{v_0(j-i)}
 \frac{\sinh(v_0\min(i,j))\sinh(v_0(M_1-\max(i,j)))}
      {w\sinh v_0\,\sinh(v_0 M_1)} .
\]
The formula follows by solving the second
difference equation and matching at \(j\).
After extracting leading exponentials the
remaining exponential is at most 1, and the
two ratios are at most \(\min(i,j)\) and
\(C(1+v_0J_1)\min(d_i,d_j)/J_1\).
The Green entry is thus bounded by
\(C(1+v_0J_1)i d_j/J_1\), also by
\(C(1+v_0J_1)d_i\).
Sum against \(1/i\), restore \(e^{-v_0 j}\),
and divide by \(J_1^2\). Duhamel in the signed
equation adds the free propagation of \(h\)
times the wall cost. Since \(L_Jh\le0\),
\(\mathfrak W(e^{uL_J}h)\le C l_J\), costing
at most two more logarithms in the normalized
time integral. This proves \eqref{eq:impulse}.
Finally use the reverse Duhamel order for
\eqref{eq:shortimpulse}, with \(P_{u-s}h\)
and the free wall entry from \(j\).
The free kernel before \(u_*\) is
\(Ce^{-c\min(j,j^2/u_*)}\) by exponential
moments of the two Poisson motion clocks.
For \(j>r_*/2\) the exponent is at least
\(c\elln^6\), and all other factors, including
\(e^{v_0j}\), are polynomial in \(n\).

\subsection{A uniform reference estimate}
On a deterministic run of length at most
\(C R^3\log R\) after an initial wait
\(O(n^2\elln)\), with probability \(1-o(1)\)
both populations have
\begin{align}
 &S\le n^{D_6},\qquad q'\le q_{\rm up}=k+C\elln/n^3,\\
 &|E_i|\le C\elln^{-90}\quad(i\le r_*),\\
 &\sum_{i\le J_1} c_i^0 |E_i|\le l_J^{-50}
       \quad\text{for all allowed large }J_1
       \text{ except on at most }\elln^C\text{ grid cells}.
 \label{eq:short-background}
\end{align}
The grid has spacing \(C_0'n^2\elln\).
For \(J_1\le r_*\) the weighted bound follows
from the local estimate without exception.
The first line uses the moment bound at the
start of this section and the delayed flux
bound at \(I=\lfloor R-C_{25}\log n\rfloor\).
Its rate differs from \(k\) by
\(O(\elln/n^3)\) by \eqref{eq:length-shift}.
Choose \(F_0\) above the support allowed by
the moment bound.

For the local line, write \(p_i=t^i\mu_i\)
for conjugated site probabilities and cut
at \(\lfloor n/2\rfloor\). The symmetric
matrix \(C_b\) on this strip is the conjugate
of \(B_{b'}+\lambda_c\). Its spectral top
is at most \(C/n^2\) by the geometric
positive eigenfunction and quadratic form.
On a sliding interval of length
\(h'=n^2/\elln^4\), put
\(D(v,z)=\exp\int_v^z(q'-\lambda_c)\).
The upper scalar bound is \(e^{C h'/n^2}\).
The stopped conjugated coordinate
bracket rate below the cut is bounded
by \(C n^{D_6} t^i/N\), exponentially
small since \(n=o(L)\) in (II).
The incoming boundary source at the
cut is polynomial in \(n\) and its
effect through \(n/4\) costs
\(P(n)e^{-c\elln^4}\), by the exponential
conjugation bound across distance \(n/5\)
for times at most \(h'\).
Using pathwise integration by parts
after the Doob bound on the primitive
martingales gives, uniformly at all
windows and endpoints before global
failure, for any fixed \(m_2\),
\[
 P_i(z):=[D(0,h')e^{z C_b}p(0)]_i
     =D(z,h')p_i(z)+O(n^{-m_2})\qquad(i\le n/4).
\]
The conjugated row/column distinction
is immaterial in this display since
\(C_b\) is symmetric. The scalar at
the left is fixed when differentiating
in \(z\). For \(z\in[h'/2,h']\) the
functions \(P_i(z)\) satisfy
\[
 \sup |P_i'|\le C\elln^2(h')^{-1}
                     (\sup |P_i|+n^{-50}).
\]
Indeed on the complex disk centered at
\(3h'/4\) of radius \(h'/2\), the
symmetric spectral bound controls their
modulus by a fixed polynomial in \(n\).
Cauchy's formula then approximates by
a Taylor polynomial of degree \(C\elln\)
on the real interval, also after one
derivative, to error \(O(n^{-51})\) in
value and \(O(n^{-51}/h')\) in derivative.
Markov's polynomial inequality on
that interval gives the displayed estimate.
Telescoping the discrete recurrence
from the wall gives
\[
 P_i=(1+i(b'-b_*)/w)P_0+
            w^{-1}\sum_{j<i}(i-j)P_j'.
\]
Taking the supremum over \(i\le2r_*\)
absorbs the derivative sum since
\(r_*^2\elln^2/h'=\elln^{-194}\), and
\(P_0\) is bounded by the real-axis
approximation with \(\mu_0\le1\).
At the endpoint of the window
\(p_i=p_0+O(\elln^{-95})\) through
\(2r_*\), since \(|b'-b_*|=O(1/n)\).
Normalization \(\sum_i t^{-i}p_i=1\)
and the geometric tail with the moment
bound give \(p_0=1-t^{-1}+O(\elln^{-95})\).
Summing to the empirical tail and using
\(h_i=1+O(i/n)\) locally proves the
second line of \eqref{eq:short-background}.

For the weighted line use the long shot
\(f_i=t^i u_i\) and the short reflected
test \(g\) at \(I\), both flattened.
As in \eqref{eq:historyloss}, integrate
the log ratio through the global
moment and flux stop. The expectation
of its integrated \(P_f+R_g\) is
\(O(\elln^5)\), since the length is
\(O_K(n^3\elln^4)\) and
\(k_g-k=O(\elln/n^3)\).
Use \(P_g\le n^{-100}\) by the
reflecting margin. On the deterministic
grid discard cells whose interval with
its predecessor costs more than
\(\epsilon_3=\elln^{-1000}\) in that
integral or in the log ratio
martingale oscillation, or whose
left endpoint backward \(f\)-test of
\(g/f\) misses by more than \(\epsilon_3\).
The expected number discarded is
\(O((\epsilon_3^{-1}+\epsilon_3^{-2})\elln^5)\)
by the quotient bracket and Doob.
The terminal test is bounded by the
shot comparison, including above
\(I\) by monotonic exponential growth
away from the last layers and flattening.
More explicitly the long shot is at
least \(c\tau_0^i/n\) for \(I\le i<F_0\),
and \(g(I)\le C\tau_0^I/n\) by the
reflected end distance. The spectral
gap and minimum mode mass give
mixing with inverse polynomial error
over one grid unit. On retained cells
the semigroup and quotient calculation
of \eqref{eq:goodcell}, now at tolerance
\(\epsilon_3\), give
\[
 \sum_{i<F_0} f_i |\mu_i-\bar\mu_i|/m_f\le C\epsilon_3,\qquad
 \bar\mu_i=t^{-i}u_i\big/\sum_{j<F_0}t^{-j}u_j .
\]
In this application the source for
\(m_g K_v^g(1/g)\) is bounded by
\((b/k_g)R_g\), so the rescaled loss is bounded uniformly in the factor \(m_g\). Vector primitive
costs do pay a polynomial factor,
absorbed by the reflecting margin.
The ratio \(g/f\) matches within
\(O(\elln/\sqrt n)\) below
\(F_0-\sqrt n\) and the complementary
mode mass is \(O(n^{-3/2})\) by the
taper and \(D_{F_0}\gtrsim n^3\).
These are smaller than \(\epsilon_3\),
justifying the transfer. The normalized
population mass reference uses
\(m_f\asymp n\) by the hyperbolic sums.

For \(i>r_*\) use \(c_i^0\le
C\elln^{100} u_i/m_f\). This follows
from \(n/i\le\elln^{100}\) and
\((J_1+1-i)/J_1\le
C\min(1,(F_0-i)/n)\), since near the
taper \(J_1\gtrsim n\).
When passing from site to tail tests
use \(u_i/u_j\le C e^{v_0(j-i)}(1+j-i)\)
for \(i\le j<F_0\) so that summing
against \(t^{i-j}\) has bounded cost.
The signed continuation in \(h_i\)
and its normalization differ from
the corresponding truncated tails by
at most \(n^{-10}\) after weighting and
summing, by the margin \(F_0-J_1\) and
the two geometric series. The first
\(r_*\) sites cost \(C\elln^{-89}\)
by the local line of
\eqref{eq:short-background}. These
bounds prove the simultaneous last
line for all caps. All discarded
cells were counted from stopped
estimates before considering any
selected pair of configurations.

\subsection{Cap comparison and iteration}
Start a step of amplitude \(d_*\ge
\max(\mathfrak W(V_0),d_0)\) with
\(d_0\) a large fixed constant and
\(d_*\le C N n^{D_6}\).
Here \(\mathfrak W(V)=\sum_{j\ge1}\tau_0^j |D_j|/j\)
for a full tail row. Put
\[
 J_1=\left\lceil\log_{\tau_0} d_*+
      K_0\log_{\tau_0}(2+\log_{\tau_0}d_*)\right\rceil ,
 \qquad \tau_0^{J_1}\asymp d_* J_1^{K_0}.
\]
Take \(K_0>10D_6+200\). The starting
discrepancy is below the cap by
integrality. Since \(\log\tau_0\ge a\), the
cap is at most \(R+C_{24}\log n\)
by \eqref{eq:inward-clock}. This
fixes \(C_{24}\) before choosing
\(F_0,I\). The bound on \(\log\tau_0\)
holds for any such upper margin.
The upper bound on the full norm
follows by geometric summation
from \(S_X+S_Y\le2n^{D_6}\).
Use an independent uniform duration
in \([H_J,2H_J]\), and for analysis
stop the full extension at the
first cap crossing, rate or moment
failure, or weighted shape failure
in \eqref{eq:short-background}.
Before the stop put \(\delta_J=l_J^{-50}\) and set
\[
 A_1=\E\int_0^{2H_J\wedge\sigma}|V_1(u)|\dd u,\qquad
 \mathcal B=J_1d_*+(J_1+J_1^2\delta_J)A_1 .
\]
Let \(Z_i=D_i-D_{i+1}\) denote the
signed site difference for \(i>0\),
\(Z_0=-D_1\).
The positive discrepancy vector
\(|Z|\) on the positive sites has
upper drift the killed motion plus
\(q_{\rm up}|Z_i|\) and source
\(|D_1|(\alpha\one_{i=1}+b'\mu_{Y,i})\).
This is the same departure and copy
split as \eqref{eq:unsigned-robin}.
Conjugate by \(\tau_0^i\) to use the
free inward kernel in
\eqref{eq:impulse}, with upper scalar
\(e^{(q_{\rm up}-k)u}\le C\)
through \(2H_J\) since
\(J_1=O_K(n\elln)\). Killing the
nonnegative vector at the stop only
decreases its expectation. The
initial conjugated sum is at most
\(C J_1d_*\) by differencing the tails.
The background bound gives
\(\sum_{i\le J_1}\tau_0^i\nu_i\le
C(J_1+J_1^2\delta_J)\) and
\(\tau_0^{J_1}\nu_{J_1+1}\le C J_1^2\).
The second Green bound in the impulse
calculation now bounds the expected
integrated \(\tau_0^i|Z_i|\) on
survival by \(C_K l_J d_i\mathcal B\)
for \(d_i=J_1+1-i\).

For the expected number \(B_j\) of
unmatched events at cut \(j\) through
the stop, the rate is bounded by
\(C(|Z_{j-1}|+|Z_j|+\sum_{i\ge j}|Z_i|+
 |D_1|\nu_j)\). Sum with geometric
weights and include the stopping
jump. The exit intensity includes
both \(\alpha|Z_{J_1}|\) and
\(b'|D_1|\nu_{J_1+1}\), the latter
arising from direct copies above the
cap. We get
\begin{equation}
 \tau_0^j B_j\le C_K l_J d_j\mathcal B,\qquad
 \Prob(\text{first stop is a cap exit})
      \le C_K\tau_0^{-J_1}(l_J\mathcal B+J_1^2 A_1).
 \label{eq:rates-moderate}
\end{equation}

Variation of constants in
\eqref{eq:moderate-signed} uses
\(P_{u-s}\exp\int_s^u(q'_X-k)\).
The initial costs via
\eqref{eq:impulse} are
\(C_K l_J^7d_*\) for the wall
integral and \(C J_1^{-6}d_*\)
for the norm at a uniform
endpoint. The background term costs
\(C_K l_J^7\delta_J A_1\) for each.
For cuts with \(j>J_1-C_{26}l_J\),
pay absolute jumps and compensators.
Either output costs at most
\[
 C_K l_J^7\sum_{\rm top}c_j^0 t^j B_j
 \le C_K l_J^{11}\bigl[(d_*+A_1)/J_1+\delta_J A_1\bigr]
\]
by \eqref{eq:rates-moderate}. The
factor \(e^{-v_0j}\) in \(c_j^0\)
changes the input jump size
\(t^j\) to \(\tau_0^j\).
At each lower cut and deterministic
observation time \(u\), include
\(e^{(q_{\rm up}-k)(u-s)}\) in
the deterministic kernel.
The remaining multiplier
\(\exp\int_s^u(q'_X-q_{\rm up})\)
is increasing in \(s\) between
0 and 1 on survival, so
integration by parts bounds the
convolution by twice the supremum
of partial integrals with the
deterministic kernel. Use Doob
on that stopped primitive to
bound each output entry by
\(C J_1^2 t^j\sqrt{B_j}\).
By \eqref{eq:rates-moderate}
and the cap length its ratio to
\(d_*+A_1\) is bounded by
\(C_K J_1^{C+K_0/2}e^{v_0j}
 \tau_0^{(j-J_1)/2}\).
The buffer \(C_{26}l_J\) pays
for these powers, both index sums
and the time integral, leaving
\(J_1^{-5}(d_*+A_1)\). The
estimate treats the coupled
cut martingales through their
individual brackets. Absorb in the wall
inequality to get \(A_1\le C_K l_J^7 d_*\).
Substitute in the endpoint and
escape bounds. The expected norm
at the uniform endpoint on survival
is \(o_{J_1}(1)d_*\), and the
chance of a first cap exit by
\(2H_J\) is at most \(J_1^{-10}\)
for sufficiently large \(J_1\).

During shape failure use the following
short-segment bound for \(J_1\ge r_*\).
On a deterministic segment of duration
at most \(u_*\), keep only the
moment, upper rate, local shape and
cap stops. Use \(C(J_1 d_*+
n^{D_6}\widehat A_1)\) in place of
\(\mathcal B\), and replace
\(J_1^2 A_1\) in the exit bound
by \(n^{D_6}\widehat A_1\).
The latter replacement uses
\(\tau_0^{J_1}\nu_{J_1+1}\le S_Y\).
It pays for direct copies of shared
particles above the cap. In the wall
inequality the forcing below
\(r_*\) costs
\(C_K l_J^7\elln^{-89}\widehat A_1\)
by the local line of
\eqref{eq:short-background}.
For higher forcing and top noise use
\eqref{eq:shortimpulse} to save any
required inverse power of \(n\).
All unweighted costs are polynomial
after the \(e^{-v_0j}\) factor.
The lower-cut square estimate still
applies with a larger buffer.
Thus \(\widehat A_1\le C_K l_J^7d_*\).
The cap exit costs at most \(n^{-12}\)
by the chosen \(K_0\).
At the deterministic endpoint the
positive inward kernel has
column sums at most one before
the bounded scalar. Summing tails
bounds \(\mathfrak W\) by a constant
times the positive discrepancy
sum. This gives stopped expected
norm at most \(n^{D_6+20}d_*\).

Use the continuous lesser-rate
coupling with independent actual
step durations, until
\(\mathfrak W\le t^{\sqrt n}\).
For at most \(C R\) steps the
caps before this threshold are
at least \(c\sqrt n\), so the sum of their
exit probabilities vanishes. Divide every
large-cap step, after drawing the
duration, into at most
\(C_K\elln^{209}\) segments of
length \(\le u_*\) and apply
the short-segment estimates at
their starts, taking the larger
of the original and current
amplitude. Conditional Markov
and a union bound show that
the norm can increase on each
such segment by at most
\(n^{D_6+35}\) relative to that
amplitude with probability
\(1-o(1)\). These estimates are
applied before classifying the
large steps. On the good
history, an irregular step must
have \(J_1>r_*\) and intersect a
discarded grid cell.
The number intersecting each such
cell is at most
\(2+O(n^2\elln/r_*^2)\) because
actual step interiors are
disjoint. Thus all irregular
steps together add at most a
fixed power of \(\elln\) to
\(\log\mathfrak W\). For regular
steps the expectation of
\(\one_{\rm regular}\log^+
(2\mathfrak W_{\rm end}/\mathfrak W_{\rm start})\)
is \(o(1)\), by the endpoint
estimate before the independent
duration is drawn. Sum before
restricting to good runs.
Consequently the total excess
is \(o_P(R)\), and the decreases
of \(\log 2\) exhaust the
initial \(\log N+O(\elln)\)
in \(C R\) steps with high
probability.

Below \(t^{\sqrt n}\) continue
through at most \(\lfloor n\rfloor\)
steps, targeting \(\mathfrak W\le d_0\)
and aborting above \(t^{n^{3/4}}\).
All caps then lie below \(r_*\).
Treat failures as killing the
norm to zero and absorb at
crossings. On active steps the
expected norm is at most a
quarter of its start for large
fixed \(d_0\). The upper crossing
costs at most
\(t^{\sqrt n-n^{3/4}}\), and
killing crossings as well bounds
interior survival by
\(4^{-\lfloor n\rfloor}t^{\sqrt n}/d_0\).
To charge first cap exits use the
increasing concave potential
\(1-1/\log(e+x)\).
Jensen and the quarter
contraction give an expected
decrease at least
\(c/\log^2(e+\mathfrak W)\)
per active step. Thus the
sum in expectation of the
exit bounds \(J_1^{-10}\)
is at most \(C(\log d_0)^{-8}\).
Choose \(d_0\) large to make
this less than \(1/8\).

At \(\mathfrak W\le d_0\)
integrality and \(\tau_0\ge 1+c\)
bound \(\sum_{i>0}i|Z_i|\)
by a fixed constant. An unmatched
left motion from a nonzero
discrepancy site occurs at
rate at least \(\beta\) and
decreases this sum by at least
one. Common jumps leave it
unchanged. The total
residual rate stays bounded
along the prescribed moves by
the copy split. Thinning gives
a fixed positive probability
of the prescribed sequence
within bounded time. Equality
on positive sites forces
equality at zero. The waits,
steps of length \(O(R^2\log R)\),
and last match fit within
\(C R^3\log R\), including
the unused extensions in the
deterministic history estimate.
Pad the true coupling after
agreement. This completes the
moderate overlap proof.

\section{The coefficient and its phase}\label{sec:conclusion}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
In (I), the overlap duration of
Proposition~\ref{prop:robin-overlap} is \(O(T)\).
In moderate (II), Proposition~\ref{prop:moderate-overlap}
gives
\[
 \frac{B_N}{T}\le C_K\Delta^3 e^{-\Delta}\log R
       \le C_K\elln.
\]
In both cases \(T\) is polynomial in \(n\).
For the remaining range of (II),
Proposition~\ref{prop:long-overlap} gives, by \(R=n\Delta\),
\[
 T/B_N\gtrsim \frac{e^\Delta}{1+\Delta\elln}.
\]
Choose the fixed split constant sufficiently large for both
\eqref{eq:long-feedback} and Proposition~\ref{prop:long-overlap}.
The moderate arguments allow that fixed constant. Thus every
point of (II) for sufficiently large \(N\) meets the hypotheses
of Proposition~\ref{prop:overlap}, along with (I) by its own
comparison. The two-duration result and \eqref{eq:timeconversion}
prove the time-first
formula, and the fixed-population argument of
Section~\ref{sec:recurrence} transfers it to
deterministic starts. At fixed \(b>b_*\),
\(I(-\infty)=1/(2\pi^2)\), so the ordinary wall
and every such wall have multiplier
\(2\pi^2 w/L^3\) on \(V_{\{R\}}+o(1)\).
At \(b=b_*\) we have \(Z=\pi/2\) and
\(I(0)=2/\pi^2\), yielding
\(\pi^2 w/(2L^3)\). At the linear shot
\(I(1)=1/3\). Formula \eqref{eq:inward-clock}
gives the full inward clock, with the matching
calculation of Section~\ref{sec:shot}. In (II) the ghost
relation also gives
\(k_R-\lambda\sim w d^2 e^{-\Delta}\), since
\(d/2-v_R\sim de^{-\Delta}\) and
\(2w\sinh(d/2)\sim wd\). The stationary mean flux
has the same leading detuning by the count centering
formula and \(T(k_R-\lambda)\sim n\). Thus the
variance rate is smaller in order than the leading
mean detuning by a factor of order \(d\).
\end{proof}

\begin{corollary}\label{cor:sweep}
For fixed \(b\ge b_*\) the scaled slope averaged
over one logarithmic population period satisfies
\[
 \frac1{\log t}\sum_{M\le N<tM}\frac{T_N\sigma_N^2}{N}
       \longrightarrow \frac{\pi^2}{3\theta}.
\]
For sufficiently large fixed \(t\), \(V_\delta\)
is nonconstant as a function of phase.
\end{corollary}
\begin{proof}
For fixed \(b\ge b_*\), the function \(D_R/M_R\)
is independent of \(N\) at a given \(R\). For
fixed \(b>b_*\), \(U_R(j)\to j+w/(b-b_*)\) at each
fixed \(j\) by the ghost equation, with
\(U_R(j)\le C(1+j)\) on the whole support.
For equality, \(U_R(j)/R\to2/\pi\) at fixed
\(j\), with a uniform bound. In both cases
geometric summation and the spectral Riemann
sum give \(D_R/M_R\sim c R^p\), for \(p=3\)
and \(p=2\) respectively. Thus on the sweep
\(R_N-R_M=\log_t(N/M)+o(1)\) uniformly, since
\(R_N/R_M\to1\). By the main formula and
continuity on the phase circle the weighted
sum is a log-uniform Riemann sum of
\(V_\delta\) over one period, giving
\eqref{eq:phase-average}.

To see strict variation for large \(t\),
in the wave construction take \(z=t^{-s}\)
with \(s\in(0,1)\). The total of the second
differences of the limiting \(U_j\) is one.
Hence \(U_0\le(C_*z)^{-1/2}\),
\(U_{-j}\le j+U_0\), and telescoping gives
\[
 |B_0(z)-U_0|\le
 C_* z\sum_{j\ge1} j t^{-j}(j+U_0)^2.
\]
Both upper bounds vanish as \(t\to\infty\)
for fixed \(s\in(0,1)\).
The periodic intercept after removal of
the logarithmic trend, evaluated at
\(s=1/4\) and \(s=3/4\), therefore has
different values for all sufficiently
large \(t\). A measure proportional to
\(x^{-2}\dd x\) in \eqref{eq:levy} would
give \(s\psi''_0(s)\) constant and the
periodic intercept constant, by twice
integrating and using
\(\psi_0(ts)=t\psi_0(s)+ts\).

It remains to show that integration
against the log-square kernel detects
the periodic variation of the measure.
The log-coordinate periodization
of \(g(u)=e^{-u}\log^2(1+e^u)\) is
absolutely and uniformly convergent.
For a frequency \(\omega\), integration
by parts and the beta integral give,
with \(p=-1+i\omega\),
\[
 \int_0^\infty x^{p-1}\log^2(1+x)\dd x
 =-\frac{2}{p}\Gamma(1+p)\Gamma(-p)
                  [\mathfrak d(1)-\mathfrak d(-p)],
\]
where \(\mathfrak d=\Gamma'/\Gamma\).
First perform the calculation for
\(-1<\Re p<0\) and then continue to
\(-2<\Re p<0\), using the integral
there. At zero frequency the value
is positive. At \(\omega\ne0\) the
imaginary part of
\(\mathfrak d(1-i\omega)\) equals
\(-\sum_{j\ge1}\omega/(j^2+\omega^2)\)
by the Euler product, and is nonzero.
Thus every nonzero Fourier mode of
the periodic measure can be detected
by the translate integral defining
\(V_\delta\). If \(V_\delta\) were constant,
uniqueness of Fourier coefficients for
finite measures on a circle would
make \(x\Pi_0(\dd x)\) uniform on log
coordinates. The intercept calculation
excludes that measure for large \(t\).
\end{proof}

\section{Relation to fluctuation results for fronts}
Asselah and Thai \cite[Theorem~1.1]{AT} study recurrence
and maximum bounds for the ordinary biased walk.
Mari\'{c}'s proposed large-population density for that walk
is stated as a conjecture \cite[Section~4]{Maric}.
Tough \cite[Theorems~1.4--1.5]{Tough} treats the limiting
jump rate and selection for Brownian motion of constant negative
drift killed on the half-line. The fixed-population recurrence
argument here admits arbitrary positive \(b\). The size-dependent
covariance bound uses the separate endpoint overlap estimates.
In particular, the normalized killed walk on this unbounded
lattice cannot have uniform contraction over initial sites at a
given time. Starts tending apart retain probability tending to
one in disjoint regions by Poisson domination of the motion and
survival tending to one as their heights tend to infinity.

Brunet and Derrida's cutoff analysis
\cite[Section~6]{BD} gives the deterministic
spectral detuning for the flux. The adjusted
linear mass identity in
Section~\ref{sec:recurrence} is also the
mechanism behind their equations
(116)--(118). The single survival tilt
in those equations gives an exact first moment of the
survival estimator. Their equation (117) compares the empirical
discounted row with the killed walk from the common initial
one-particle law. The long-time equivalent in (118) uses a fast
decaying initial law. The discount is fixed at \(1-1/N\) by the
parent averaging identity. Its value there supplies no derivative
at the origin of the count transform. Here the true endpoint
comparison bounds the tail in \eqref{eq:timeconversion}, and the
product transform identifies the short-window variances entering
that finite difference.

In the phenomenology of fluctuating pulled
fronts, Brunet, Derrida, Mueller and Munier
\cite{BDMM} obtain the cubic logarithmic scale
and the logarithmic response of a front
to a rare excursion. Maillard
\cite[Theorem~1.1]{Maillard} proves a
finite-dimensional fluctuation limit for
quantiles of branching Brownian motion with spatial selection.
In the binary case with rate \(1/2\), the initial positions
are independent with density proportional to
\(e^{-x}\sin(\pi x/L_{\rm B})\) on \((0,L_{\rm B})\), where
\(L_{\rm B}=\log N+3\log\log N\). The limiting Lévy
measure uses the image of a multiple of
\(x^{-2}\dd x\) under \(x\mapsto\log(1+x)\).
The absorbing Brownian branching system of
Berestycki, Berestycki and Schweinsberg
\cite{BBS} supplies another cubic-scale
limit for a different population rule.
D'Ambrosio \cite[Theorems~1 and 3]{DAmbrosio} considers the
exact-size Brownian system with splitting at rate \(1/2\)
and deletion of the leftmost particle at each split.
Theorems~1 and 3 concern ranks, with the fixed-window joint
limit under gap equilibrium, the independent initial profile
above, or after a deterministic relaxation \(a_N\) with
\(a_N/L_{\rm B}^{5/2}\to\infty\). Theorem~3 gives the
time-first rate from deterministic starts. The variance constant there is
\(\pi^4/3\) on the cubic logarithmic clock.
On the present lattice the count symbol
uses a discretely homogeneous jump
measure, with the same logarithmic
response for the signed clock and
opposite jump sign for the count.
The fluctuation observable arises from
birth at the death times at a fixed wall.

Wu and Peng \cite[Theorem~1]{WuPeng}
take the long-time limit first for
cumulants of the signed mass displaced from a step in the It\^o--Walsh
stochastic logistic Fisher--KPP equation with noise coefficient
\(N^{-1/2}\sqrt{u(1-u)}\) and step initial data. Their variance
rate multiplied by \((\log N)^3\) tends to \(2\pi^4/3\).
The proof uses conditional moments and mixing to control mixed
cumulants away from the diagonal. Those estimates concern the
relative SPDE profile. Here both the conditioning and overlap
are for the actual lattice configuration, and
\eqref{eq:exactprod}--\eqref{eq:Mellin} retain the simultaneous
copy and discount. The continuous jump calculation integrates
\(\log^2(1+x)x^{-2}\) to \(\pi^2/3\). On the lattice,
one unit of weighted jump mass per logarithmic period
\(\theta\) gives the phase average \(\pi^2/(3\theta)\)
in \eqref{eq:phase-average}. The ordinary-wall expression
uses \(L=\log N/\theta\), and \(\sigma_N^2\) is the variance
per unit physical time of \(Q/N\). In the convention
\(\Var(Q_u/N)\sim 2D_N u\) one has \(D_N=\sigma_N^2/2\).

For the same survival estimator at
fixed physical duration, the
population-first central limit theorem
of Cérou, Delyon, Guyader and Rousset
\cite[Theorem~2.1 and (2.2)]{CDGR}
identifies a different limit operation.
Fix an inward wall \(0<b<b_*\) and start independently from
the geometric quasi-stationary law \(\nu\) of killing rate
\(\lambda\). The one-particle
conditioned law is \(\nu\) at all times and its survival is
\(p_s=e^{-\lambda s}\). Killing is soft, with bounded intensity
\(b\one_0\). The motion rates are bounded, so the time-dependent
backward survival test \(e^{(u-s)B}\one\), which lies in
\([0,1]\), has bounded jump carré du champ on the fixed
physical interval. Independent exponential clocks give distinct
death times almost surely and the total rate bound precludes
explosion. Applying the fixed-duration survival CLT and the
logarithmic delta method gives the variance of the Gaussian
limit for the normalized count at \(\sqrt N\) scale,
\[
 G(u)=\lambda u+2\lambda\int_0^u
  \Var_\nu\bigl(e^{\lambda s}e^{sB}\one\bigr)\dd s .
\]
Indeed the survival estimate is \(e^{-AQ_u}\), and division
of its limiting variance by \(p_u^2\) gives the displayed
formula since \(NA=1+O(1/N)\).
For \(h=e^{ax}\) the transformed walk
has stationary law \(\nu h/\nu(h)\),
so the integrand test converges to
\(h/\nu(h)\) and is bounded by \(h\).
If \(\nu(h^2)<\infty\), dominated
convergence yields
\(G(u)/u\to 2\lambda\nu(h^2)/\nu(h)^2-\lambda\).
In the weakly inward range treated here,
\(\nu(h^2)=\infty\) and Fatou forces the
integrand to diverge. This comparison keeps the population
limit first at each fixed \(u\). The count variance theorem
uses a separate bound on the lag covariances with the time
limit first. The finite-grid result concerns deterministic
observations of the stationary count and asserts finite-dimensional
convergence.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{10}
\bibitem{AT}
A.~Asselah and M.-N.~Thai.
A note on the rightmost particle in a Fleming-Viot process.
\href{https://arxiv.org/abs/1212.4168}{arXiv:1212.4168}.

\bibitem{BBS}
J.~Berestycki, N.~Berestycki and J.~Schweinsberg.
The genealogy of branching Brownian motion with absorption.
\emph{Ann. Probab.} \textbf{41} (2013), 527--618.
\href{https://arxiv.org/abs/1001.2337}{arXiv:1001.2337}.

\bibitem{BD}
\'{E}.~Brunet and B.~Derrida.
The flux of particles in a one-dimensional Fleming-Viot process.
\href{https://arxiv.org/abs/2601.16029v2}{arXiv:2601.16029v2}
(2026).

\bibitem{BDMM}
\'{E}.~Brunet, B.~Derrida, A.~H.~Mueller and S.~Munier.
Phenomenological theory giving the full statistics of the
position of fluctuating pulled fronts.
\emph{Phys. Rev. E} \textbf{73} (2006), 056126.
\href{https://doi.org/10.1103/PhysRevE.73.056126}
     {doi:10.1103/PhysRevE.73.056126}.

\bibitem{CDGR}
F.~C\'erou, B.~Delyon, A.~Guyader and M.~Rousset.
A central limit theorem for Fleming-Viot particle systems with soft killing.
\href{https://arxiv.org/abs/1611.00515}{arXiv:1611.00515}.

\bibitem{DAmbrosio}
I.~D'Ambrosio.
What the median reveals about ancestry in branching Brownian
motion with selection.
\href{https://hexagonmath.org/pdf/2612.09185v1}
     {Hexagon Math preprint 2612.09185v1} (2026).

\bibitem{Maillard}
P.~Maillard.
Speed and fluctuations of \(N\)-particle branching Brownian
motion with spatial selection.
\emph{Probab. Theory Related Fields} \textbf{166} (2016),
1061--1173.
\href{https://arxiv.org/abs/1304.0562}{arXiv:1304.0562}.

\bibitem{Maric}
N.~Mari\'{c}.
Fleming-Viot particle system driven by a random walk on
\(\mathbb N\).
\emph{J. Stat. Phys.} \textbf{160} (2015), 548--560.
\href{https://doi.org/10.1007/s10955-015-1275-0}
     {doi:10.1007/s10955-015-1275-0}.

\bibitem{Tough}
O.~Tough.
Selection principle for the Fleming-Viot particle system on
the positive half-line with constant negative drift.
\emph{J. Eur. Math. Soc.}, published online (2025).
\href{https://doi.org/10.4171/jems/1713}{doi:10.4171/jems/1713}.

\bibitem{WuPeng}
P.~Wu and Q.~Peng.
Long-Time Cumulants of the Stochastic Logistic Fisher--KPP Front.
Zenodo preprint (2026).
\href{https://doi.org/10.5281/zenodo.25666489}
     {doi:10.5281/zenodo.25666489}.
\end{thebibliography}
\end{document}